\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}

\usepackage{amsmath, amsthm, amsfonts, amssymb}
\allowdisplaybreaks[4]
\usepackage{booktabs}
\usepackage{url}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[ruled, linesnumbered]{algorithm2e}

\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{RGB}{23,57,83}
\definecolor{sea}{RGB}{0,111,119}
\definecolor{rust}{RGB}{179,68,27}
\definecolor{slate}{RGB}{81,98,110}
\tikzset{paper/.style={font=\small,draw=ink,text=ink,line cap=round,line join=round,>={Stealth[length=4pt,width=4pt]}},
client/.style={circle,fill=ink,draw=white,line width=.35pt,inner sep=0pt,minimum size=5pt},
site/.style={rectangle,draw=ink,line width=.85pt,fill=white,minimum size=6.5pt,inner sep=0pt},
guide/.style={dashed,draw=slate,thin},axis/.style={draw=slate,thin,->}}
\usepackage[
    hypertexnames=false,
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue
]{hyperref}

\colorlet{navy}{ink}
\colorlet{amber}{rust}
\definecolor{pale}{RGB}{227,243,240}
\definecolor{meadow}{RGB}{217,239,235}
\definecolor{sand}{RGB}{252,235,215}
\definecolor{mist}{RGB}{230,238,249}
\tikzset{ball/.style={draw=sea,line width=.8pt,fill=meadow},outer/.style={draw=slate,densely dashed,line width=.65pt},optcenter/.style={draw=ink,fill=white,line width=1pt,rectangle,inner sep=2.35pt},selected/.style={draw=rust,fill=rust,rectangle,inner sep=2.4pt},lost/.style={draw=rust,line width=1pt}}
\newcommand{\cloud}[2][ink]{\foreach \xx/\yy in {#2}{\filldraw[draw=white,fill=#1,line width=.35pt] (\xx,\yy) circle (2.25pt);}}
\newcommand{\crosspoint}[2]{\draw[lost] (#1-.075,#2-.075)--(#1+.075,#2+.075) (#1-.075,#2+.075)--(#1+.075,#2-.075);}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\eps}{\epsilon}
\setlist{leftmargin=1.8em,itemsep=2pt,topsep=4pt,parsep=0pt}
\usepackage{array,microtype}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\poly}{\mathrm{poly}}

\newcommand{\one}{\mathbf 1}

\hypersetup{bookmarksnumbered=true}

\title{Optimal FPT Approximation for (Capacitated)\\$k$-Median and $k$-Means with Arbitrarily Many Outliers}
\author{}
\date{\vspace{-4em}}
\begin{document}
\maketitle
\begin{abstract}
We give deterministic combinatorial $(1+2/e+\eps)$- and $(1+8/e+\eps)$-approximation algorithms for metric $k$-Median and $k$-Means with Outliers, respectively, even with nonuniform hard capacities. The running time is $2^{\poly(k,1/\eps)}N^{O(1)}$, where $N$ is the total number of points and candidate centers. The ratios match the conditional lower bounds for the standard problems up to $\eps$; the runtime is parameterized by $k,\eps$ only and not by the number of outliers.

We also obtain FPT approximation schemes in doubling metrics and Euclidean space. In bounded doubling dimension the running time is near-linear for fixed accuracy, with an additive term depending only on $k$, the dimension and the accuracy. Without capacities this term is singly exponential in $k$ for fixed dimension and accuracy.
\end{abstract}

\paragraph{AI Disclosure and Collaboration}

This manuscript is contributed by Tianle Jiang. The proofs in this manuscript were developed primarily by GPT-6.3 Astra, using suggestions from the contributor as starting points. 

This manuscript intentionally does not have human authorship, and the contributor is organizing a collaboration with the goal of understanding the results and ultimately producing a high quality exposition within the next couple of months. 

\section{Introduction}
In $k$-Median and $k$-Means we open at most $k$ centers and assign the input points to them so as to minimize the sum of distances or squared distances, respectively. We consider two common constraints. With \emph{outliers}, we may discard up to $z$ points. With \emph{hard capacities}, each candidate center can be opened at most once and has its own upper bound on the number of points it can serve.

Cohen-Addad et al.~\cite{icalp/Cohen-AddadG0LL19} obtained fixed-parameter tractable (FPT) algorithms with approximation ratios $1+2/e+\eps$ and $1+8/e+\eps$ for the standard problems. For every fixed $\eps>0$, the only parameter is $k$. Can we achieve the same guarantees when we can discard points, when the centers have capacities, or when both constraints are present?

There are two obstacles. First, the number of outliers may be large even when we want to open very few centers. For example, we might want to discard a constant fraction of the input. An algorithm whose running time contains a factor $z^k$ would then take $n^{\Omega(k)}$ time. The reduction of Agrawal et al.~\cite{jair/AgrawalISX23} gives the two ratios above with $z$ as an additional parameter. Second, with capacities, assigning a point to its nearest open center may leave too little capacity for other points. For nonuniform hard capacities and outliers, Jaiswal and Kumar~\cite{isaac/Jaiswal023} obtained ratios $3+\eps$ and $9+\eps$ with $z$ as an additional parameter.

We resolve both issues. Our algorithms achieve the same ratios as for the standard problems, respect all three constraints and use only $k$ and $\eps$ as parameters. They are deterministic and combinatorial. In particular, we can find suitable candidate centers without sampling from the input or constructing a coreset.

\subsection{Our Results}

Let $X$ be the set of $n$ points and $\F$ the set of candidate centers, and write $N=n+|\F|$. Throughout, $0<\eps<1$. We use $\ell=1$ for $k$-Median and $\ell=2$ for $k$-Means, and write $\rho_\ell=1+(3^\ell-1)/e$.

\begin{theorem}\label{thm:main}
In general metrics, $k$-Median and $k$-Means with nonuniform hard capacities and arbitrary outliers admit deterministic combinatorial $(\rho_\ell+\eps)$-approximation algorithms. Table~\ref{tab:main} gives the running times with and without each constraint.
\end{theorem}

\begin{table}[ht]
\centering
\caption{General metrics with supplied candidate centers. Each entry omits a factor $N^{O(1)}$ with absolute exponent.}\label{tab:main}
\begin{tabular}{@{}lcc@{}}
\toprule
& All points served & Arbitrary number of outliers\\
\midrule
Without capacities & $(2k/\eps)^{O(k)}$ & $(2k/\eps)^{O(k^2+k\log(2/\eps))}$\\
With hard capacities & $2^{\poly(k,1/\eps)}$ & $2^{\poly(k,1/\eps)}$\\
\bottomrule
\end{tabular}
\end{table}

In several special metric spaces we obtain FPT approximation schemes. The same algorithms cover all four settings of Table~\ref{tab:main}. We may take $z=0$, set all capacities to $n$, or do both. Recall that a metric has doubling dimension at most $d$ if every ball can be covered by $2^d$ balls of half its radius.

\begin{theorem}\label{thm:geo}
In metrics of doubling dimension $d\ge1$, both problems with supplied candidate centers, nonuniform hard capacities and arbitrary outliers admit a $(1+\eps)$-approximation in expected time
\[
 (2/\eps)^{O(d)} N\log^{O(1)}(2N)+k^{O(k)}(2/\eps)^{O(dk)} .
\]
Without capacities the running time improves to
\[
 (2/\eps)^{O(d)} N\log^{O(1)}(2N)+(2/\eps)^{O(dk)} .
\]
The guarantee holds on every run. In Euclidean $\R^d$ the time bound is deterministic, also for $k$ freely placed labeled centers with prescribed capacities, in which case $N=n$.
\end{theorem}

The exponent of $\log(2N)$ in Theorem~\ref{thm:geo} is independent of all the parameters. Only the preprocessing time in a doubling metric depends on random choices. For comparison, the near-linear time scheme for arbitrary $k$ in~\cite{polycomp} has a multiplicative dependence $2^{(2/\eps)^{O(d^2)}}$ on dimension and accuracy. Here the term multiplying the input size is only $(2/\eps)^{O(d)}$ up to logarithmic factors.

When the Euclidean dimension is large, we can avoid the dependence on $d$ altogether in the number of distance queries.

\begin{theorem}\label{thm:scheme}
In Euclidean space of arbitrary dimension with supplied candidate centers, both problems with nonuniform hard capacities and arbitrary outliers admit deterministic $(1+\eps)$-approximation algorithms using $2^{\poly(k,1/\eps)}N^{O(1)}$ arithmetic operations and distance queries.
\end{theorem}

\paragraph{Optimality.}
As in the standard problems~\cite{icalp/Cohen-AddadG0LL19,klm}, assume that for every sufficiently small constant $\gamma>0$ no FPT algorithm in $k$ distinguishes the following cases of Maximum $k$-Coverage. Either $k$ sets cover the universe or every $k$ sets cover at most a $1-1/e+\gamma$ fraction. Make a point for each element and a candidate center for each set. Give incident pairs distance one, nonincident pairs distance three, and distinct locations on the same side distance two. These distances form a metric. With $z=0$ and unrestricted loads, the average cost is one in the first case and at least $1+(3^\ell-1)(1/e-\gamma)$ in the second. This proves the conditional optimality of Theorem~\ref{thm:main}.

\paragraph{Dependence on the input size.}
We count arithmetic operations and distance queries, suppressing polynomial dependence on bit length for rational inputs. For doubling metrics we assume coincident labels are identified by location. For Euclidean space we use the real RAM with floor and square roots. For fixed $k,\eps$ our general-metric algorithm without capacities takes $O(n|\F|\log^{O_{k,\eps}(1)}(2N))$ time even with outliers. When $z=\Theta(n)$ and $|\F|=\Theta(n)$ a quadratic number of distance queries can be necessary even for $k=2$ and sufficiently small $\eps$. Section~\ref{sec:queries} proves this even for Euclidean distances in the distance oracle model of Theorem~\ref{thm:scheme}. A distance query takes $O(d)$ time given coordinates in $\R^d$.

\subsection{Related Work}

\paragraph{Standard clustering and outliers.}
Cohen-Addad et al.~\cite{icalp/Cohen-AddadG0LL19} use a coreset to guess a point near each optimal center and then maximize a submodular function under a partition matroid constraint. We also measure the improvement over an initial assignment cost. We give a deterministic way of finding the nearby locations that works even when the set of points to be served is unknown. For the standard problems with rational distances, OpenAI~\cite{OpenAI26} and Zhu~\cite{Zhu26} report polynomial-time algorithms for fixed accuracy attaining the respective ratios.

The outlier formulation goes back to Charikar et al.~\cite{soda/CharikarKMN01}. Polynomial-time approximations include iterative rounding~\cite{stoc/KrishnaswamyLS18,mp/GuptaMZ25} and a combinatorial $(9+\eps)$-approximation for $k$-Means~\cite{jiang}. A different approach reduces clustering with outliers to clustering without outliers~\cite{jair/AgrawalISX23,isaac/Jaiswal023,aaai/ZhangPLHLF26}. In particular, Agrawal et al.~\cite{jair/AgrawalISX23} obtained the optimal FPT ratios without capacities, with $z$ as an additional parameter. Theorem~\ref{thm:main} achieves these ratios for arbitrary $z$ in FPT time parameterized by $k$ alone for every fixed $\eps$.

\paragraph{Capacitated clustering.}
Cohen-Addad and Li~\cite{cl19} used coresets to obtain FPT approximation ratios of $3+\eps$ and $9+\eps$ for capacitated $k$-Median and $k$-Means, respectively. Their full version also gives Euclidean approximation schemes for both objectives with supplied centers and no outliers. Dai, Li and Peng~\cite{dai} obtained a $(3+\eps)$-approximation for general monotone symmetric norms of the assignment distances. Taking the Euclidean norm and adjusting the accuracy gives the factor $9+\eps$ for the sum of squared distances. Their setting also includes the maximum distance. More recently, Anand et al.~\cite{anand26} gave a deterministic FPT $(1+2/e+\eps)$-approximation for capacitated $k$-Median without outliers. With some nontrivial effort, their approach appears to extend to a $(1+8/e+\eps)$-approximation for capacitated $k$-Means. Theorem~\ref{thm:main} improves the dependence on $k$ and $1/\eps$ in the running time from $2^{(O(1/\eps))^{O(k)}}$ to $2^{\poly(k,1/\eps)}$ and allows arbitrarily many outliers.

For capacitated $k$-Median with outliers, Dabas, Gupta and Inamdar~\cite{dabas} obtained a $(3+\eps)$-approximation by constructing a coreset. Jaiswal and Kumar~\cite{isaac/Jaiswal023} allow a broad class of constraints on the composition of clusters. Both algorithms include $z$ among their parameters.

A useful way to study the assignment to fixed centers is through the dual of a minimum-cost flow problem. Prabhu et al.~\cite{pssw} use concentration of dual solutions to analyze sampling for capacitated coresets. Here we use the dual to compare the savings from different choices of centers for all load vectors at once.

\paragraph{Special metrics.}
In doubling metrics, Cohen-Addad, Feldmann and Saulpic~\cite{jacm/Cohen-AddadFS21} obtained near-linear time schemes for the standard problems and bicriteria guarantees with outliers. Cohen-Addad~\cite{capdoubling} studied uniform capacities without outliers. Jaiswal and Kumar~\cite{isaac/Jaiswal023} gave Euclidean schemes with both constraints and the outlier count as a parameter. Abbasi et al.~\cite{abbasi} and Bhore, Gadekar and Inamdar~\cite{bgi} developed general approaches through scatter dimension. The outlier reduction in~\cite[Section 5.3]{bgi} also depends exponentially on the number of outliers.
\subsection{Overview of the Algorithms}

The key decision is which points to assign as soon as we choose a center. The outlier algorithm makes these assignments and specifies how many more points each center needs. The capacitated algorithm chooses centers that work for all such requirements simultaneously. We first explain why the requirements depend on the choice of centers.

\paragraph{Which points should we assign jointly?}
With outliers we may have many isolated groups of points, only a few of which should be kept. Guessing even one point of each optimal cluster can take $n^k$ time. Instead, suppose we guess approximately how much each cluster costs. We can then find a center serving as many points as possible at the guessed cost. Why not take these points and repeat?

Consider two unit-capacity centers at $0$ and $2$ on the line and points at $-1$ and $1$. Both centers can serve one point at distance one. If the first takes $1$, the second is left with $-1$, at distance three. Assigning the points jointly costs only two for either objective. Even if we have chosen the right centers, we may have to undo an earlier assignment.

Capacities also change which points we can discard. An outlier may coincide with one full center while another center serves points at a large distance.

We maintain a set $U$ of \emph{shared} points to be assigned jointly, initially empty. Outside $U$, each center reserves its own \emph{private} points as soon as we choose it. To see what information we need, consider an optimal center $c_i$ serving $g_i$ points, possibly at capacity. If we reserve $p_i$ private points at a replacement center of at least the same capacity, we still need $g_i-p_i$ points from $U$. Two difficulties remain. We do not know $g_i$, and the private points we want for one center may already be reserved by another. With no outliers we can take $U=X$ from the beginning.

\paragraph{How much overlap can we afford?}
An outlier within distance $R$ of $c_i$ can replace a lost point for at most $R^\ell$, even at a full center. If we can spend an additional $\Delta$ on this cluster, we can tolerate about $\Delta/R^\ell$ lost points, provided there are enough nearby outliers. This suggests increasing $R$ until the number of outliers in the ball times $R^\ell$ reaches the estimated optimum. This choice gives us enough replacements to round $p_i$ and tolerate earlier reservations. It also guarantees that the outliers in the ball of half the radius are cheap to serve.

Suppose the overlap is too large even with these replacements. If many of the reserved points are close to $c_i$, we can use them to find a neighborhood of $c_i$ and add it to $U$. This takes care of all nearby points of that cluster at once. Otherwise the reserved points account for a significant amount of the cost still outside $U$, and we add the reservations themselves. We try these possibilities without knowing the optimal clusters. On one branch, $U$ grows only a bounded number of times and remains cheap to serve by a few centers.

There is still a counting problem. Rounding to multiples of roughly $\Delta/R^\ell$ might leave far too many choices for $p_i$. We first try serving entire clusters privately. If this fails for $i$, the largest count we can serve privately is less than $g_i$. It is also nearly as large as the private part of the optimal cluster, unless there is a conflict. We show that either this private part is small or the shared part is small, since otherwise we can already add a neighborhood using $U$. Thus the private count is either near zero or near the computable maximum. These two short intervals suffice to guess $p_i$.

\paragraph{From $3^\ell$ to $1+(3^\ell-1)/e$.}
We now have to choose centers that serve their private points and also give a good assignment on $U$. Consider the points $A_i$ assigned to $c_i$ in a comparison assignment on $U$, of total cost $C$. Ignoring small additive errors, for each nonempty $A_i$ we can guess a ball containing $c_i$ whose radius is the average distance for $k$-Median or the root mean square distance for $k$-Means on $A_i$. The cheap assignment of \emph{all} of $U$ bounds how many balls we need to try.

Moving each center anywhere in its ball adds at most twice this radius to each distance. By the triangle inequality the total cost is at most $3^\ell C$, even if we charge each point its worst cost in the corresponding ball. These worst costs play the role of the auxiliary facilities of Cohen-Addad et al.~\cite{icalp/Cohen-AddadG0LL19}. It suffices to recover a $1-1/e$ fraction of the saving achieved by the optimal centers, since
\[
 \frac1e\,3^\ell C+\left(1-\frac1e\right)C
 =\left(1+\frac{3^\ell-1}{e}\right)C .
\]
Without capacities the saving is submodular even if we need only the cheapest $q$ points of $U$. We use a deterministic greedy algorithm that allows the available candidates to change as we reserve points.

\paragraph{Why do prices help with capacities?}
With capacities, opening a better center can change the assignments at other centers. The saving need no longer be submodular. Suppose first that we prescribe the number of points each center serves on $U$. Give center $i$ a price $\lambda_i$ per point. A point now minimizes its assignment cost plus the price of the center. Subtracting the total price of the prescribed loads gives a lower bound on the assignment cost, and maximizing over prices makes this bound tight.

Fix the prices and consider one point. Suppose its cheapest cost including prices is eight under the worst costs above. If two chosen centers offer costs two and four including prices, they save the intervals $[2,8)$ and $[4,8)$. The saving is the length of their union, six. Changing the prices changes the intervals and can change which center gives the saving. To see why the loads disappear, write $q_i$ for the prescribed load of center $i$, and let $B_x$ and $D_x$ be the cheapest costs for $x$ including prices before and after the choices. The difference of the two dual bounds is
\[
 \left(\sum_{x\in U} B_x-\sum_i q_i\lambda_i\right)
 -\left(\sum_{x\in U} D_x-\sum_i q_i\lambda_i\right)
 =\sum_{x\in U}(B_x-D_x).
\]
Here a dummy center serves the points left out at cost zero before prices. If one choice of centers recovers enough of the saving for \emph{every} price vector, it works for every load vector. This is what lets us use the same choice for the unknown loads $g_i-p_i$.

We round costs to integers and estimate which levels each optimal center covers. There are two ways an estimate can fail. The estimated saving may be too small, or choosing an actual center may lose too much of the estimated saving. A concave lower bound on the probability of a union gives a test for the first error. The probability that all other centers miss a level gives a test for the second. We show that only a small family of tests is needed. Trying all corresponding corrections yields a branch on which the squared error decreases until the estimates suffice.

\paragraph{Approximation schemes.}
If we can refine each candidate set until all its members serve $A_i$ nearly as cheaply as $c_i$, we can simply choose a center of largest capacity that can take $p_i$ private points. This removes the savings maximization in all four settings. In high-dimensional Euclidean space, two candidates can be far apart and still have almost identical distances to most of the points. We group the candidates by these distances. A bound on the sum of the eigenvalues of a second moment matrix limits the number of groups, independently of the ambient dimension.

In doubling metrics a conflict gives even more information. The reserved points locate a small cell near $c_i$. This already gives small relative error for points far from $c_i$. For the remaining points, exchanging a farthest assigned point with a closer outlier shows that a neighborhood of $c_i$ is cheap to serve even with capacities. A second search inside this neighborhood yields a cell good for the entire cluster. We can now fix one more center and recompute every assignment. There are at most $k$ such steps. To obtain the additive dependence on $k$ in Theorem~\ref{thm:geo}, we preprocess the input so that each step takes time polynomial in $\log N$ for fixed parameters.

\paragraph{Removing the factor $k^{O(k)}$ without capacities.}
There are two reasons that choosing one center at a time is expensive. We might try the same centers in many orders, and we might scan all points for each choice. We use a common upper bound on the distance from an inlier to its center, as in Section~\ref{sec:fast}. At this scale we rank the cells according to how many points a single center in the cell can serve at a given cost. An optimal center outside the first few cells can be replaced by a center whose assigned points are disjoint from the other clusters. Thus only polynomially many cells in the parameters need further attention.

Within these cells, placing a fine net at every scale would still give too many choices. Below a fixed fraction of the cluster radius, we need a finer net only if moving a center to a nearby reference center could substantially increase the cost of points in a certain annulus. Counting these annuli gives $k(2/\eps)^{O(d)}$ candidates for each group of interacting cells. We enumerate subsets of at most $k$ candidates. The representation of distances used for the general scheme lets us evaluate each subset without scanning the points again.

\paragraph{Organization.}
Section~\ref{sec:common} gives the candidate sets and the standard algorithm. Section~\ref{sec:capacity} and Appendix~\ref{app:tests} give the capacitated algorithm. Section~\ref{sec:outliers} adds outliers to either algorithm. For full coverage, the proof of the general metric result ends in Section~\ref{sec:common} without capacities and in Section~\ref{sec:capacity} with capacities. Readers interested only in the uncapacitated case can go directly from Section~\ref{sec:common} to Sections~\ref{sec:outliers} and~\ref{sec:fast}. Sections~\ref{sec:schemes} and~\ref{sec:geometry} give the common approximation scheme in doubling metrics. Section~\ref{sec:single} gives the faster uncapacitated implementation, using only Sections~\ref{sec:cells} and~\ref{sec:hist} from the data structure. Appendix~\ref{app:metrics} proves Theorem~\ref{thm:scheme} for Euclidean space of arbitrary dimension. All these schemes can be read independently of Section~\ref{sec:capacity}.

\section{Choosing Centers for a Given Set of Points}\label{sec:common}

\subsection{Problem Setting and Notation}\label{sec:setting}

We are given $n$ points $X$ and a set $\F$ of candidate centers in a metric space with distance $d$. Each $v\in\F$ has an integer capacity $u_v$ and may be opened at most once. We may assume $0\le u_v\le n$. Taking all capacities equal to $n$ gives the uncapacitated problem. Given $k$ and $z$, our goal is to open at most $k$ centers and assign $m=n-z$ points to them, respecting every capacity. We call the assigned points \emph{inliers} and the discarded points \emph{outliers}. Since costs are nonnegative, we may always discard exactly $z$ points. Points and candidate centers have distinct labels even when their locations coincide. We fix an order on each set for breaking ties.

Write $\ell=1$ for $k$-Median and $\ell=2$ for $k$-Means. For a set of points $A$ and a set of centers $C$, let
\[
 d(x,C)=\min_{v\in C}d(x,v),\qquad f(A,C)=\sum_{x\in A}d(x,C)^\ell,\qquad f(A,v)=f(A,\{v\}).
\]
Thus $f(A,C)$ ignores capacities. With capacities, an assignment to $c_1,\ldots,c_t$ consists of disjoint sets $G_1,\ldots,G_t\subseteq X$, where $|G_i|\le u_{c_i}$. Its cost is $\sum_i f(G_i,c_i)$. We write $\opt$ for the minimum cost over $t\le k$ distinct centers and assignments with $\sum_i |G_i|=m$. Throughout, $\B(v,r)$ is a closed ball, $[t]=\{1,\ldots,t\}$, $a_+=\max\{a,0\}$, and $\log$ denotes the natural logarithm.

For fixed open centers, an optimal assignment can be computed by minimum-cost flow. Send $m$ units from a source to a sink through two layers of vertices corresponding to points and centers. The arcs leaving the source have capacity one. The arc from $x$ to $v$ has cost $d(x,v)^\ell$ and the arc from $v$ to the sink has capacity $u_v$. All other costs are zero. Integrality gives the desired assignment. Without capacities we simply keep the $m$ points closest to the open centers.

\paragraph{Preliminary steps.}
We may assume $1\le k\le\min\{n,|\F|\}$ by truncation. Feasibility is equivalent to the $k$ largest capacities summing to at least $m$. To check whether $\opt=0$, order the candidate centers at each location by nonincreasing capacity. For each successive center count the additional points at that location it can serve. These counts are nonincreasing, so we can take the $k$ largest counts over all locations, respecting the local order in case of ties. Their sum is the maximum number of points served at zero cost. This also handles $m=0$.

Fix an optimum of positive cost with nonempty clusters $G_i$ and centers $c_i$. The algorithm guesses their number $t\le k$ and a value $P$ such that $\opt\le P\le2\opt$. In general metrics we can try each positive $d(x,v)^\ell$ multiplied by $2^j$ for $0\le j\le\lceil\log_2 n\rceil$. Indeed, the largest cost in the optimal assignment lies between $\opt/n$ and $\opt$. Sections~\ref{sec:fast} and~\ref{sec:cells} give faster ways of guessing $P$. For the rest of the paper set
\[
 \delta=1/\lceil 10^4/\eps\rceil,\qquad \Delta=\delta P/k .
\]
We can afford an additive error of order $\Delta$ for each cluster. All guesses in the paper mean enumeration. The algorithm returns the cheapest feasible solution it finds, and the analysis follows one sequence of guesses.

\paragraph{Keeping the centers distinct.}
With hard capacities we give each index $i$ a set $\F_i\subseteq\F$ from which to choose its center. We require the sets to be disjoint and, for some guess, $c_i\in\F_i$ for all $i$. This is the usual color coding step for hard capacities~\cite{cl19,dai}. Label the candidates by $1,\ldots,|\F|$. Among the first $1+\lceil k^2\log_2(2|\F|)\rceil$ primes there is a prime for which the optimal labels are distinct modulo that prime. Otherwise the product of all these primes would divide the nonzero product of the pairwise label differences, whose absolute value is at most $|\F|^{\binom{k}{2}}$. Enumerate the prime and a distinct residue for each index. The prime number theorem bounds the primes by $\poly(k,\log(2N))$, so a sieve suffices. Without capacities we can take $\F_i=\F$ and merge repeated openings.

\subsection{How to Restrict the Candidate Centers}\label{sec:representatives}

Suppose for now that we are given a set $U$ of points to assign jointly. With no outliers we will simply take $U=X$. With outliers we will construct $U$ gradually. Some centers may already serve enough points outside $U$ and can be omitted from the present problem. We relabel the remaining indices as $1,\ldots,t$ whenever convenient, keeping $k$ as the original upper bound.

We make two assumptions about $U$.
\begin{enumerate}
\item All of $U$ can be served by at most $h$ candidate centers at cost at most $2hP$ ignoring capacities. We know the bound $h$, which will be polynomial in $k$ and $1/\eps$.
\item There are centers $c_i\in\F_i$ and disjoint sets $A_i\subseteq U$ with
\begin{equation}\label{eq:comparison}
 C_U:=\sum_i f(A_i,c_i)\le 2P .
\end{equation}
\end{enumerate}
We call the second assignment the \emph{comparison assignment}. Neither assignment is given. The first accounts for every point, including any outliers in $U$, and will let us bound the number of guesses. The second specifies the cost we aim to match and may leave many points unassigned. When $U=X$ and $z=0$ the optimal assignment serves both purposes with $h=k$.

\paragraph{What would a good guess give us?}
Consider a nonempty $A_i$. Suppose we could find a ball containing $c_i$ of radius $r_i$ with $|A_i|r_i^\ell=f(A_i,c_i)$. Moving $c_i$ anywhere in this ball increases each distance by at most $2r_i$. The triangle inequality for the $\ell$-norm of the vector of assignment distances gives a new cost of at most
\[
 \left(f(A_i,c_i)^{1/\ell}+2r_i|A_i|^{1/\ell}\right)^\ell=3^\ell f(A_i,c_i).
\]
In fact, this bound holds even if each point takes its worst possible center in the ball. Following the approach of Cohen-Addad et al.~\cite{icalp/Cohen-AddadG0LL19}, we will use this upper bound to measure the savings from choosing better centers.

Guessing an arbitrary point of $A_i$ for every $i$ could take $n^k$ time. To see how to reduce the number of guesses, increase $|A_i|r_i^\ell$ by $\Delta$. For any nonempty $A\subseteq U$, if $|A|r^\ell=f(A,c)+M$ with $M>0$, each point of $A$ outside $\B(c,r)$ contributes more than $r^\ell$ to the cost. Thus
\begin{equation}\label{eq:mass}
 |U\cap\B(c,r)|r^\ell\ge |A|r^\ell-f(A,c)=M .
\end{equation}
The smaller the radius, the more points must lie in the ball for this inequality to hold. This is the reason to consider the product of the number of points and the radius raised to power $\ell$, as in~\cite{dupre,jiang}.

\begin{lemma}\label{lem:ref}
We can find at most $3h$ reference centers $R$ with $f(U,R)\le110hP$, and a set $Y\subseteq U\cup\F$ of $\poly(h,k,1/\delta)\log(2N)$ locations such that for all $c\in\F$ and $r>0$,
\[
 |U\cap\B(c,r)|r^\ell\ge\Delta\quad\Longrightarrow\quad d(c,Y)\le(1+\delta)r.
\]
The time is $\poly(h,k,1/\delta)n|\F|\log^{O(1)}(2N)$.
\end{lemma}
\begin{proof}
Assume $U$ is nonempty, since otherwise we can return empty sets. We first find $R$. At each $v\in\F$ grow a ball until $|U\cap\B(v,r_v)|r_v^\ell\ge P$. With the point distances sorted as $d_1\le\cdots\le d_{|U|}$, we have $r_v^\ell=\min_j\max\{P/j,d_j^\ell\}$. Process candidates by nondecreasing $r_v$ and add $v$ to $R$ if all earlier selections are farther than $4r_v$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[paper,x=1cm,y=1cm]
 \draw[outer] (0,0) circle (1.76);
 \draw[outer] (3.54,.36) circle (1.392);
 \draw[ball] (0,0) circle (.88);
 \draw[ball] (3.54,.36) circle (.696);
 \cloud{-.63/.24,-.58/-.26,.39/-.48,.24/.66,-.11/-.68,3.08/.65,3.10/.18,3.19/-.12,3.85/-.11,3.96/.45,3.68/.89,4.06/.08,3.45/.64}
 \cloud[slate]{-1.3/.67,-1.03/-.95,1.21/-.62,1.62/.03,2.54/.58,2.71/-.39,4.42/1.03,4.61/-.18}
 \node[optcenter,label=below:$v$] at (0,0) {};
 \node[optcenter,label=below:$w$] at (3.54,.36) {};
 \draw[->,sea] (.13,.06)--(.803,.36) node[midway,above,ink] {$r_v$};
 \draw[->,sea] (3.65,.45)--(4.10,.77);
 \node[above,slate] at (0,1.88) {$\B(v,2r_v)$};
 \node[above,slate] at (3.54,1.84) {$\B(w,2r_w)$};
 \draw[slate!40] (5.54,-1.78)--(5.54,1.98);
 \begin{scope}[shift={(9.0,0)}]
  \draw[outer] (0,0) circle (1.76);
  \draw[ball] (0,0) circle (.88);
  \node[optcenter,label=below:$v$] at (0,0) {};
  \cloud{-.63/.24,-.58/-.26,.39/-.48,-.11/-.68}
  \node[client] (x) at (.24,.66) {};
  \node[left] at (x) {$x$};
  \node[selected,label=right:$c$] (c) at (2.65,.55) {};
  \draw[->,rust,thick] (x)--(c) node[pos=.37,above,ink] {$>r_v$};
  \draw[slate] (.09,-.06)--(1.59,-.76) node[pos=.5,below,ink] {$2r_v$};
 \end{scope}
\end{tikzpicture}
\caption{The solid balls have reached the threshold $|U\cap\B(v,r_v)|r_v^\ell\ge P$. The selection rule makes the doubled balls disjoint (left). If none of the fixed centers lies in a doubled ball (right), every point of its solid ball travels more than $r_v$. These points alone contribute at least $P$.}\label{fig:growing}
\end{figure}

Fix $h$ or fewer centers serving all of $U$ at cost at most $2hP$. Figure~\ref{fig:growing} illustrates the following packing argument. The balls $\B(v,2r_v)$ for $v\in R$ are disjoint. At most $h$ contain one of the fixed centers. In every other ball the points within $r_v$ of $v$ cost at least $|U\cap\B(v,r_v)|r_v^\ell\ge P$ in total at the fixed centers. Thus $|R|\le h+2h$. For a nonempty cluster $A$ of a fixed center $c$, use~\eqref{eq:mass} with $M=P$. In particular $|A|r^\ell=f(A,c)+P$ and $r_c\le r$. Whether $c$ is selected or skipped, the rule gives $d(c,R)\le4r_c$. Hence
\begin{align*}
 f(A,R)&\le\sum_{x\in A}(d(x,c)+4r)^\ell\\
 &\le 2 f(A,c)+2\cdot 4^\ell |A|r^\ell\\
 &\le 2 f(A,c)+32\big(f(A,c)+P\big).
\end{align*}
The second line uses $(a+b)^\ell\le2(a^\ell+b^\ell)$ for $\ell\in\{1,2\}$. Summing over at most $h$ clusters gives $f(U,R)\le 4hP+32(2hP+hP)\le110hP$.

We next improve the distance guarantee from $4r$ to $(1+\delta)r$. Give $x\in U$ weight $d(x,R)^\ell$. At each candidate keep the smallest closed ball of weight at least $\delta^\ell\Delta$, if one exists. Repeatedly select a point hitting the largest number of remaining balls, deleting those it hits. If $\mathcal B$ is the current family and the chosen point hits $b$ balls, double counting gives
\begin{align*}
 |\mathcal B|\delta^\ell\Delta
 &\le\sum_{B\in\mathcal B}\sum_{x\in B\cap U}d(x,R)^\ell\\
 &=\sum_{x\in U}d(x,R)^\ell\,|\{B\in\mathcal B:x\in B\}|
 \le b\cdot110hP .
\end{align*}
Thus each step hits at least a $\delta^\ell\Delta/(110hP)$ fraction of the remaining balls. Starting with at most $|\F|$ balls, we select $O((hP/(\delta^\ell\Delta))\log(2|\F|))$ points. Add them to $R$ to obtain $Y$.

If $d(c,R)>(1+\delta)r$, each point of $\B(c,r)$ has weight greater than $(\delta r)^\ell$. A ball satisfying the hypothesis therefore contains a kept ball at $c$, and hence a selected point. Sorting the point distances at each candidate and scanning the point--center pairs once per greedy step gives the time bound.
\end{proof}

\begin{lemma}\label{lem:lists}
We can enumerate $(2hk/\delta)^{O(k)}\log^{O(k)}(2N)$ choices of candidate sets $V_i\subseteq\F_i$. Define $b_{xi}=\max_{v\in V_i}d(x,v)^\ell$. For some choice,
\begin{equation}\label{eq:baseline}
 c_i\in V_i\quad\text{for all }i,\qquad \sum_i\sum_{x\in A_i}b_{xi}\le 3^\ell C_U+80\delta P .
\end{equation}
\end{lemma}
\begin{proof}
For $A_i\ne\varnothing$, take $r_i^\ell=(f(A_i,c_i)+\Delta)/|A_i|$. By~\eqref{eq:mass} and Lemma~\ref{lem:ref} guess $y_i\in Y$ and $\widehat r_i$ with
\[
 d(y_i,c_i)\le(1+\delta)r_i\le \widehat r_i\le(1+\delta)^2r_i .
\]
Use a grid of ratio $1+\delta$ from $(\Delta/n)^{1/\ell}$ through the first entry above $4P^{1/\ell}$. Take $V_i=\F_i\cap\B(y_i,\widehat r_i)$. Figure~\ref{fig:move} illustrates the resulting detour. For each $x\in A_i$ and every $v\in V_i$,
\[
 d(x,v)\le d(x,c_i)+d(c_i,y_i)+d(y_i,v)\le d(x,c_i)+2\widehat r_i .
\]
The same bound holds for the maximum distance in the definition of $b_{xi}$. Taking the $\ell$-norm over $A_i$ gives
\begin{align*}
 \left(\sum_{x\in A_i}b_{xi}\right)^{1/\ell}
 &\le \left(\sum_{x\in A_i}(d(x,c_i)+2\widehat r_i)^\ell\right)^{1/\ell}\\
 &\le f(A_i,c_i)^{1/\ell}+2\widehat r_i |A_i|^{1/\ell}\\
 &\le f(A_i,c_i)^{1/\ell}+2(1+\delta)^2(f(A_i,c_i)+\Delta)^{1/\ell}.
\end{align*}
The second inequality is the triangle inequality for the norm. The last substitutes the definition of $r_i$. Since $1+2(1+\delta)^2\le3+4.1\delta$ and $\delta\le10^{-4}$, raising this coefficient to power $\ell$ gives at most $3^\ell+30\delta$. Consequently
\begin{align*}
 \sum_i\sum_{x\in A_i}b_{xi}
 &\le (3^\ell+30\delta)\sum_i(f(A_i,c_i)+\Delta)\\
 &\le 3^\ell C_U+30\delta C_U+(3^\ell+30\delta)k\Delta\\
 &\le 3^\ell C_U+80\delta P ,
\end{align*}
where the last line uses $C_U\le2P$ and $k\Delta=\delta P$.

For empty $A_i$ include the option $V_i=\F_i$. Discard guesses with empty candidate sets. The number of choices follows from the bound on $|Y|$ and the $O(\delta^{-1}\log(2kn/\delta))$ grid values.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[paper]
 \filldraw[ball] (0,0) circle (1.87);
 \draw[outer,fill=mist,fill opacity=.48] (-1.47,-.14) circle (1.87);
 \cloud{-2.62/.31,-1.89/-.91,-.95/.26,-2.01/.47,-1.02/-1.28,-2.24/1.26,-.36/-.86,-1.6/1.26,-3.11/-.63,-2.71/-1.25,-1.16/-.72,-.5/.80}
 \node[optcenter,label=below:$c_i$] (c) at (-1.47,-.14) {};
 \node[selected,label=right:$v_i$] (v) at (1.57,.57) {};
 \node[client,label=above:$y_i$] (y) at (0,0) {};
 \node[client,label=above:$x$] (x) at (-3.86,.97) {};
 \draw[ink,thick] (x)--(c);
 \draw[->,rust,thick] (c)--(y)--(v);
 \draw[sea,->] (.03,-.10)--(.82,-1.68) node[midway,right] {$\widehat r_i$};
 \draw[slate,->] (-4.65,-1.67) node[below,ink] {cluster scale $r_i$}--(-2.81,-1.44);
 \node[sea] at (1.71,1.97) {candidate ball};
 \begin{scope}[shift={(3.42,0)}]
  \node[anchor=west,text=ink] at (0,1.05) {$d(x,v_i)$};
  \node[anchor=west] at (0,.35) {$\le d(x,c_i)+d(c_i,y_i)+d(y_i,v_i)$};
  \node[anchor=west] at (0,-.35) {$\le d(x,c_i)+2\widehat r_i$};
  \node[anchor=west,slate] at (0,-1.15) {The same bound holds for every $v_i\in V_i$.};
 \end{scope}
\end{tikzpicture}
\caption{A candidate ball centered at $y_i$ contains $c_i$. The detour through $y_i$ bounds the cost even for the worst candidate for $x$. The dashed circle shows the cluster scale. Some points of $A_i$, including $x$, may lie outside it.}\label{fig:move}
\end{figure}

\subsection{Recovering the Savings Without Capacities}\label{sec:slots}

Suppose we are to serve $q\le\sum_i |A_i|$ points of $U$. For each $x\in U$ we can pay $\min_i b_{xi}$ before we even decide which centers to open. Once a center $v_i\in V_i$ is opened for every $i$, the nearest of these centers can only be cheaper. Let $H(S)$ be the sum of the $q$ smallest values of
\[
 \min\{\min_i b_{xi},d(x,S)^\ell\},\qquad x\in U ,
\]
where $d(x,\varnothing)=\infty$. For the correct guess in Lemma~\ref{lem:lists}, $H(\varnothing)\le3^\ell C_U+80\delta P$ and $H(\{c_i:i\in[t]\})\le C_U$. These inequalities follow by taking any $q$ points of the comparison assignment. We write $H(c)$ and $H(v)$ for the values on complete choices of centers, and use the same convention for other set functions.

Let $g(S)=H(\varnothing)-H(S)$ be the saving from opening $S$. It is monotone and submodular, i.e., the marginal gain $g(v\mid S)=g(S\cup\{v\})-g(S)$ does not increase when $S$ grows. Indeed, at any cost threshold $r$, a point is covered if $\min_i b_{xi}\le r$ or $d(x,S)^\ell\le r$. We have
\[
 H(S)=\int_0^\infty\big(q-|\{x\in U:x\text{ is covered at }r\}|\big)_+\,dr ,
\]
by counting the number of the $q$ smallest costs above $r$. At each threshold, the decrease on adding $v$ is the smaller of the current shortfall and the number of newly covered points. Both are nonincreasing under inclusion. In particular the argument allows the $q$ points themselves to change.

\paragraph{Why several passes?}
The task is now to maximize a monotone submodular function subject to choosing one center from each $V_i$, a partition matroid constraint on labeled copies. We use a deterministic version of the continuous greedy approach~\cite{ccpv,icalp/Cohen-AddadG0LL19}. In one pass, choosing the first center irrevocably could use up all the gain available to the last center. Instead, give each index $J$ slots and fill one slot per index in each pass. When evaluating a choice we consider one uniformly chosen slot per index. Thus filling a slot only affects a $1/J$ fraction of the outcomes, and there are only $J^k$ outcomes to enumerate.

In Section~\ref{sec:outliers}, we will also assign points outside $U$ each time we fill a slot. This can change which candidates are available later. Section~\ref{sec:fast} will charge a penalty for failing to take enough such points. We give the rule with these two features here. For the standard problem all candidates remain available and all penalties are zero.

\begin{lemma}\label{lem:slots}
In each of $J$ passes, for each $i$ we are given a nonempty subset of $V_i$ with nonnegative penalties on its members. Both may depend on all earlier choices. We choose one member and store it with its current penalty. Suppose that $c_i$ is always available with penalty at most $\pi_i^*$ when we choose from $V_i$. Then we can return one stored choice $v_i$ per index, with stored penalty $\pi_i$, such that
\[
 g(v)-\sum_i\pi_i\ge \big(1-(1+1/J)^{-J}\big)g(c)-\sum_i\pi_i^* .
\]
The algorithm uses at most $J^k$ marginal evaluations per available candidate at each step. It need not know $\pi_i^*$.
\end{lemma}
\begin{proof}
Choose a slot uniformly and independently for each index and let $S$ contain the centers in the chosen slots, ignoring empty slots. We evaluate expectations by enumeration. Write $S_{-i}$ for the choice omitting index $i$. In pass $j$, visit the indices in order and fill slot $j$ at $i$ with an available center $v$ maximizing
\[
 \alpha_{j-1}\E[g(v\mid S_{-i})]-\pi_i(v),\qquad \alpha_j=(1+1/J)^{j-J},
\]
where $\pi_i(v)$ is its current penalty. Use each newly filled slot immediately.

Let $S_j$ be the random set after pass $j$. Write $\bar g_j=\E[g(S_j)]$ and let $\bar\pi_j$ be the expected total penalty, counting repeated centers separately. A new entry $v$ at $i$ affects the outcome exactly when slot $j$ is sampled at $i$. Thus its contributions to the two expectations are $\E[g(v\mid S_{-i})]/J$ and $\pi_i(v)/J$.

For the analysis, use the same random slot numbers throughout a pass. The set $S_{-i}$ at the time we fill the slot is then contained in the final $S_j$ for every outcome. Comparing our choice with the available $c_i$ and summing over the pass gives
\begin{align*}
 &\alpha_{j-1}(\bar g_j-\bar g_{j-1})-(\bar\pi_j-\bar\pi_{j-1})\\
 &\qquad\ge \frac1J\sum_i\big(\alpha_{j-1}\E[g(c_i\mid S_{-i})]-\pi_i^*\big)\\
 &\qquad\ge \frac{\alpha_{j-1}}J\sum_i\E[g(c_i\mid S_j)]-\frac1J\sum_i\pi_i^* .
\end{align*}
The second inequality uses diminishing returns. Applying it once more, now as we add the comparison centers in order, gives
\begin{align*}
 \sum_i g(c_i\mid S_j)
 &\ge\sum_i g(c_i\mid S_j\cup\{c_1,\ldots,c_{i-1}\})\\
 &=g(S_j\cup\{c_1,\ldots,c_t\})-g(S_j)\ge g(c)-g(S_j).
\end{align*}
Taking expectations and moving $\alpha_{j-1}\bar g_j/J$ to the left changes the coefficient of $\bar g_j$ to $(1+1/J)\alpha_{j-1}=\alpha_j$. This is why we chose these weights. We obtain
\[
 (\alpha_j\bar g_j-\bar\pi_j)-(\alpha_{j-1}\bar g_{j-1}-\bar\pi_{j-1})
 \ge (\alpha_j-\alpha_{j-1})g(c)-\frac1J\sum_i\pi_i^* .
\]
Both sides telescope over the $J$ passes. Since $\alpha_J=1$ and $\bar g_0=\bar\pi_0=0$, we have $\bar g_J-\bar\pi_J\ge(1-\alpha_0)g(c)-\sum_i\pi_i^*$. Return the best of the at most $J^k$ final outcomes in gain minus penalty.
\end{proof}

For $J=1/\delta$, $(J+1)\log(1+1/J)\ge1$ gives $\alpha_0\le (1+\delta)/e\le 1/e+\delta$. Thus
\begin{align}
 H(v)+\sum_i\pi_i
 &\le \alpha_0 H(\varnothing)+(1-\alpha_0)H(c)+\sum_i\pi_i^*\notag\\
 &\le \alpha_0(3^\ell C_U+80\delta P)+(1-\alpha_0)C_U+\sum_i\pi_i^*\notag\\
 &\le (1+(3^\ell-1)\alpha_0)C_U+80\delta P+\sum_i\pi_i^*\notag\\
 &\le \rho_\ell C_U+110\delta P+\sum_i\pi_i^*,\qquad
 \rho_\ell=1+(3^\ell-1)/e .\label{eq:greedytarget}
\end{align}
Here the extra error is bounded by $80\delta P+\delta(3^\ell-1)C_U\le96\delta P$.

\paragraph{The standard problems.}
Set $U=X$, $h=k$, $q=n$, and $A_i=G_i$. Enumerate the candidate sets of Lemma~\ref{lem:lists} and apply Lemma~\ref{lem:slots} with zero penalties. Since $C_U=\opt$ and $P\le2\opt$,~\eqref{eq:greedytarget} proves the approximation guarantee. Apart from guessing $P$, there are $(2k/\eps)^{O(k)}\log^{O(k)}(2N)$ choices. The number of operations per choice is at most $(2/\eps)^{O(k)}N^{O(1)}$. We will repeatedly use the inequality
\begin{equation}\label{eq:absorb}
 \log^u(2N)\le 2N(u/e)^u\quad(u>0),
\end{equation}
obtained by maximizing $x^u e^{-x}$. This gives the claimed $(2k/\eps)^{O(k)}N^{O(1)}$ time.

\section{Hard Capacities}\label{sec:capacity}

For each optimal cluster we now have a candidate set $V_i$ containing $c_i$. We can make sure that the chosen center has capacity at least $u_{c_i}$ by taking a center of largest capacity in $V_i$. By Lemma~\ref{lem:lists} this already gives factors $3$ and $9$ up to the rounding error. Can we first remove some candidates so that this simple choice also recovers a $1-1/e$ fraction of the possible savings?

There is a difficulty with applying the argument of Section~\ref{sec:slots}. Opening a better center may change the assignment even of the points that it does not serve. For example, consider $k$-Median on the line with points at $0,1$ and two unit-capacity centers initially at $2,-1$. Move the first center to $0$ and the second to $1$. The original cost is two. Either move alone leaves the cost at two, while both moves reduce it to zero. The saving from the second move \emph{increases} after the first one.

\subsection{Choosing Centers Before Knowing Their Loads}\label{sec:loads}

We first explain the guarantee we need. Given disjoint $A_i\subseteq U$ assigned to $c_i$, we want disjoint $A'_i\subseteq U$ assigned to $v_i$ with $|A'_i|=|A_i|$ for every $i$. We can change which points are assigned, including which points are left out. With outliers the number of points required from $U$ may itself depend on how many points we can assign outside $U$ to each $v_i$. The important property is that the \emph{same} choice of centers works for all these load vectors.

The algorithm enumerates restrictions of the candidate sets. In one execution it processes the indices in order. It gives a nonempty subset of $V_i$ to a fixed deterministic selection rule, which returns a member $v_i$ of that subset. The subset at the next index may depend on this choice. The rule may keep track of its earlier choices, starting afresh in each execution. For example, it can always choose a center of largest capacity. We will give the rule for outliers in Section~\ref{sec:requests}.

\begin{theorem}\label{thm:uniform}
Fix a selection rule as above, and let $a=1-(1-1/k)^k$. Given the candidate sets and bounds of Lemma~\ref{lem:lists}, we can enumerate executions in $2^{\poly(h,k,1/\delta)}N^{O(1)}$ time, in addition to the cost of applying the rule. For each tuple $(c_1,\ldots,c_t)\in\prod_i V_i$ there is an execution in which the subset presented at index $i$ contains $c_i$ for every $i$. Its choices $v_i$ satisfy the following guarantee.

For every family of disjoint $A_i\subseteq U$ with $C_U=\sum_i f(A_i,c_i)\le2P$, there are disjoint $A'_i\subseteq U$ with $|A'_i|=|A_i|$ and
\begin{equation}\label{eq:strong}
 \sum_i f(A'_i,v_i)\le (1-a)\sum_i\sum_{x\in A_i} b_{xi}+a C_U+30\delta P .
\end{equation}
\end{theorem}

The theorem compares assignments with prescribed loads, independent of the physical capacities. We use it with a rule ensuring that the new centers can accommodate those loads. On the guess in Lemma~\ref{lem:lists}, substituting~\eqref{eq:baseline} into~\eqref{eq:strong} gives
\begin{align}
 \sum_i f(A'_i,v_i)
 &\le (1-a)(3^\ell C_U+80\delta P)+a C_U+30\delta P\notag\\
 &\le \big(1+(3^\ell-1)(1-1/k)^k\big)C_U+110\delta P\notag\\
 &\le \rho_\ell C_U+110\delta P .\label{eq:capbound}
\end{align}
Here $1-a=(1-1/k)^k\le1/e$ and $\rho_\ell=1+(3^\ell-1)/e$ as in~\eqref{eq:greedytarget}.

\paragraph{Application without outliers.}
Take $U=X$, $h=k$ and $A_i=G_i$. Use the largest-capacity rule, so that in the guaranteed execution $u_{v_i}\ge u_{c_i}\ge |G_i|$. The sets $A'_i$ partition $X$ and give a feasible assignment. Evaluate the centers of each execution by minimum-cost flow. This proves Theorem~\ref{thm:main} with capacities and $z=0$. The factor in~\eqref{eq:capbound} also gives the slightly stronger bound for finite $k$ with outliers.

\paragraph{Proof idea.}
We will attach a price to each center. At fixed prices every point simply compares its assignment costs plus the corresponding prices. The saving at a point is then the length of a union of intervals, as in Figure~\ref{fig:price}. The assignment dual will allow us to postpone specifying the loads, provided we can prove a saving for \emph{all} prices.

We do not know the intervals of the optimal centers. Instead we maintain estimates of which cost levels they cover. Two things could go wrong. The estimates might predict too little saving, or replacing the estimates by actual centers might lose too much of the predicted saving. In either case one of a small number of computable tests detects an error in the estimates. We cannot tell which test does so because the optimal centers are unknown. We try every test and prove that along some branch the squared error decreases. This is the only search within the proof of Theorem~\ref{thm:uniform} after an initial refinement of the candidate sets.

\subsection{Assignment Prices and Coverage}\label{sec:prices}

Let $D(v)_{xi}=d(x,v_i)^\ell$. For a nonnegative matrix $D$ and integers $q_i\ge0$ with $\sum_i q_i\le |U|$, write
\[
 \Phi(D;\mathbf q)=\min\left\{\sum_i\sum_{x\in A_i}D_{xi}: A_i\subseteq U\text{ disjoint},\ |A_i|=q_i\right\}.
\]
Equivalently, add a dummy center $0$ with cost zero and load $q_0=|U|-\sum_i q_i$. Now every point must be assigned. For any prices $\lambda_i$ the assignment cost is at least
\begin{equation}\label{eq:dualvalue}
 L_\lambda(D;\mathbf q)=\sum_{x\in U}\min_{0\le i\le t}(D_{xi}+\lambda_i)-\sum_{i=0}^t q_i\lambda_i .
\end{equation}
Indeed, if $\sigma(x)$ denotes the center receiving $x$, including the dummy, then
\begin{align*}
 \sum_{x\in U}D_{x,\sigma(x)}
 &=\sum_{x\in U}(D_{x,\sigma(x)}+\lambda_{\sigma(x)})-\sum_{i=0}^t q_i\lambda_i\\
 &\ge\sum_{x\in U}\min_i(D_{xi}+\lambda_i)-\sum_{i=0}^t q_i\lambda_i .
\end{align*}
By duality for minimum-cost flow,
\begin{equation}\label{eq:dual}
 \Phi(D;\mathbf q)=\max_{\lambda\ge0} L_\lambda(D;\mathbf q).
\end{equation}
To see the dual explicitly, give the constraint assigning each $x$ a variable $\beta'_x$ and the load equality at $i$ a variable $-\lambda_i$. The constraints are $\beta'_x\le D_{xi}+\lambda_i$, so maximizing over the $\beta'_x$ gives~\eqref{eq:dualvalue}. All prices may be shifted by the same constant without changing the value. This allows us to take them nonnegative.

For integral costs it suffices to consider integral prices. In fact, for $0\le s<1$ replace each price by $\lfloor\lambda_i+s\rfloor$. Integrality of $D$ gives
\begin{align*}
 \min_i(D_{xi}+\lfloor\lambda_i+s\rfloor)
 &=\min_i\lfloor D_{xi}+\lambda_i+s\rfloor\\
 &=\left\lfloor\min_i(D_{xi}+\lambda_i)+s\right\rfloor .
\end{align*}
For any real $b$, the average of $\lfloor b+s\rfloor$ over $s\in[0,1)$ equals $b$, since it exceeds $\lfloor b\rfloor$ by one on a set of length $b-\lfloor b\rfloor$. Thus averaging preserves both sums in~\eqref{eq:dualvalue}, and some integral vector attains at least the original value.

\paragraph{The saving at a fixed price vector.}
Suppose for now that the assignment costs at candidate centers are nonnegative integers $C_{xi}(v_i)$, bounded above by integers $B_{xi}$ independent of the choices. Write $C(v)$ for the resulting matrix. For the dummy center use $C_{x0}=B_{x0}=0$. For integral $\lambda\ge0$, let
\[
 \beta_x=\min_{0\le i\le t}(B_{xi}+\lambda_i),\qquad
 G_\lambda(v)=\sum_{x\in U}\left(\beta_x-\min_{0\le i\le t}(C_{xi}(v_i)+\lambda_i)\right).
\]
Here and below the dummy term is fixed. For $x$, candidate $v_i$ covers the integer levels $s$ with $C_{xi}(v_i)+\lambda_i\le s<\beta_x$. The number of levels covered by at least one candidate is exactly the saving at $x$. In particular,
\[
 L_\lambda(C(v);\mathbf q)=L_\lambda(B;\mathbf q)-G_\lambda(v).
\]
All dependence on the loads is in the first term. Figure~\ref{fig:price} shows why we want a bound on the saving that holds for every price vector.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[paper,x=.655cm,y=.73cm]
\foreach \dx/\price/\startlevel/\win/\saved in {0/0/2/2/6,11.6/4/6/4/4}{
 \begin{scope}[shift={(\dx,0)}]
 \node at (4,2.87) {$\lambda_1=\price,\ \lambda_2=0$};
 \draw[axis] (-.14,-.18)--(8.82,-.18) node[right] {$s$};
 \draw[guide] (8,-.18)--(8,2.45);
 \foreach \x in {0,2,4,6}{\draw[slate] (\x,-.12)--(\x,-.26) node[below=2pt] {$\x$};}
 \node[below] at (8,-.27) {$\beta_x$};
 \fill[sea] (\startlevel,1.89) rectangle (8,2.19);
 \fill[rust] (4,1.13) rectangle (8,1.43);
 \fill[ink] (\win,.25) rectangle (8,.62);
 \node[left] at (0,2.04) {$v_1$};
 \node[left] at (0,1.28) {$v_2$};
 \node[left] at (0,.435) {union};
 \node[white,font=\footnotesize] at ({(8+\win)/2},.435) {\saved\ levels};
 \draw[sea,densely dotted] (\startlevel,1.89)--(\startlevel,.62);
 \draw[rust,densely dotted] (4,1.13)--(4,.62);
 \end{scope}
}
\end{tikzpicture}
\caption{Each bar $[a,b)$ represents the integer levels $a,\ldots,b-1$. The two costs are $2,4$, both upper bounds are $8$, and the dummy price is $8$. Raising $\lambda_1$ from zero to four moves the first bar's left endpoint from two to six. The cheaper center changes and the union loses two levels.}\label{fig:price}
\end{figure}

\begin{lemma}\label{lem:interpolate}
Suppose that for all nonnegative integral price vectors,
\begin{equation}\label{eq:allprices}
 G_\lambda(v)\ge aG_\lambda(c)-n.
\end{equation}
Then simultaneously for every load vector $\mathbf q$,
\[
 \Phi(C(v);\mathbf q)\le (1-a)\Phi(B;\mathbf q)+a\Phi(C(c);\mathbf q)+n .
\]
\end{lemma}
\begin{proof}
For every such $\lambda$,
\begin{align*}
 L_\lambda(C(v);\mathbf q)
 &=L_\lambda(B;\mathbf q)-G_\lambda(v)\\
 &\le L_\lambda(B;\mathbf q)-a G_\lambda(c)+n\\
 &=(1-a)L_\lambda(B;\mathbf q)+a L_\lambda(C(c);\mathbf q)+n\\
 &\le (1-a)\Phi(B;\mathbf q)+a\Phi(C(c);\mathbf q)+n .
\end{align*}
Maximize over $\lambda$. The same argument works with upper bounds in place of exact loads and a prescribed total number of points to serve. Give the dummy center capacity equal to the number we may leave out. The dual prices for upper bounds are nonnegative, and rounding them down after adding $s$ still works. Nonnegative costs allow us to use the entire dummy capacity.
\end{proof}

\paragraph{Why the error is $n$.}
We will use units of $\eta=\delta P/n$. Rounding each cost up to a multiple of $\eta$ increases the cost of any assignment by at most $\delta P$. Losing $n$ levels in~\eqref{eq:allprices} costs another $\delta P$. The main benefit is that the coverage problem is now finite. We still have to control the number of levels over which the estimates can be inaccurate.

\subsection{Which Costs Can Vary?}\label{sec:freeze}

A candidate far from many points in $U$ could have arbitrarily large total assignment cost, even when we are interested only in assignments of cost at most $2P$. We first restrict each $V_i$ further by guessing approximate distances from $c_i$ to the reference centers. For a point close to its reference center compared with these guessed distances, every remaining choice incurs nearly the same cost. We can charge the maximum cost on such a point, thereby removing it from the coverage problem for this index.

\begin{lemma}\label{lem:freeze}
With $(\poly(h,1/\delta)\log(2N))^{O(hk)}$ guesses we can restrict the candidate sets, keeping $c_i$ for some guess, and construct integral costs $C_{xi}(v)$ with upper bounds $B_{xi}$. For each $i$ there is a set $U_i\subseteq U$ such that $C_{xi}(v)=B_{xi}$ outside $U_i$ and
\begin{equation}\label{eq:variable}
 \sum_{x\in U_i}B_{xi}\le M,\qquad M=(2000h/\delta^2+4)n/\delta .
\end{equation}
For every remaining $v\in V_i$, $d(x,v)^\ell\le\eta C_{xi}(v)\le\eta B_{xi}\le b_{xi}+\eta$. For any disjoint $A_i$ with $C_U\le2P$,
\begin{equation}\label{eq:frozen}
 \eta\sum_i\sum_{x\in A_i} C_{xi}(c_i)\le C_U+21\delta P .
\end{equation}
\end{lemma}
\begin{proof}
For each reference center $y\in R$ from Lemma~\ref{lem:ref} and each $i$, guess the interval containing $d(c_i,y)$ and retain the candidates satisfying all these guesses. Use an initial interval $[0,\delta P^{1/\ell}/n)$, intervals $[r,(1+\delta)r)$ up to the first endpoint above $(110h+4)P^{1/\ell}$, and a last unbounded interval. The number of guesses follows from $|R|\le3h$. For each point $x$ let $y$ be its nearest reference center and let $t_x=d(x,y)$. Consider the interval for $y$ at index $i$.
\begin{enumerate}
\item If it is the last interval, every cost at $x$ exceeds $2P$, since $t_x^\ell\le110hP$. No comparison assignment of cost at most $2P$ uses this pair.
\item If it is a geometric interval with $t_x<\delta r$, all distances from $x$ to the remaining candidates are between $(1-\delta)r$ and $(1+2\delta)r$. Replacing each cost by the maximum thus increases it by a factor at most $(1+4\delta)^2\le1+10\delta$.
\end{enumerate}
In both cases replace the costs by their maximum over the restricted candidate set. Let $U_i$ consist of the remaining points and keep their costs unchanged. Divide all costs by $\eta$ and round up to obtain $C_{xi}(v)$, and take $B_{xi}$ to be their maximum at $x,i$. The increase on the comparison assignment in original units is at most $10\delta C_U+n\eta\le21\delta P$.

For $x\in U_i$, either we used the initial interval or $r\le t_x/\delta$. Thus every distance there is at most $3t_x/\delta+\delta P^{1/\ell}/n$. We bound the sum of the rounded maxima by charging the first term to the reference assignment and the second to all $n$ points. By Lemma~\ref{lem:ref},
\begin{align*}
 \eta\sum_{x\in U_i} B_{xi}
 &\le \sum_{x\in U_i}\big(3t_x/\delta+\delta P^{1/\ell}/n\big)^\ell+n\eta\\
 &\le 2(3/\delta)^\ell f(U,R)+2n(\delta P^{1/\ell}/n)^\ell+n\eta\\
 &\le (18/\delta^2)\cdot110hP+2\delta P+\delta P\\
 &\le(2000h/\delta^2+4)P=\eta M .
\end{align*}
For empty $U$ no refinement is needed.
\end{proof}

In particular, the rows outside $U_i$ never contribute any covered levels through index $i$. They enter only in the common upper bounds. There are at most $M$ levels left per index. The search depth will depend on $M/n$, which by~\eqref{eq:variable} is independent of $n$.

\subsection{How to Estimate the Savings}\label{sec:potential}

For each index $i$, the unknown center $c_i$ determines a binary vector with coordinates
\[
 (x,r)\in\Omega_i:=\{(x,r):x\in U_i,\ 0\le r<B_{xi},\ r\text{ an integer}\}.
\]
For a candidate $v\in V_i$, write $w_{iv}(x,r)=\one\{C_{xi}(v)\le r\}$ and let $w_i^*=w_{ic_i}$. We maintain a vector $y_i\in[0,1]^{\Omega_i}$ estimating $w_i^*$. It is initially zero and always nondecreasing in $r$ for each $x$. For a price vector $\lambda$, a point $x$ and a level $0\le s<\beta_x$, use $r=s-\lambda_i$ in column $i$. Missing coordinates have value zero. In particular $r<0$ cannot give coverage. We may pad up to $k$ columns with zeros.

\paragraph{From a fractional estimate to a saving.}
Think of the shifted entries at $(x,s)$ as probabilities of covering that level. The probability that at least one independent choice covers the level is
\[
 F(p)=1-\prod_{i=1}^k(1-p_i).
\]
For binary columns this simply tests coverage. To see how much coverage the estimates promise, we would like a concave lower bound on $F$. Given the sum of the probabilities, the product of their complements is maximized when they are equal. Thus by the arithmetic-geometric mean inequality
\begin{align}
 F(p)&=1-\prod_i(1-p_i)\notag\\
 &\ge 1-\left(\frac{1}{k}\sum_i(1-p_i)\right)^k
 =1-\left(1-\frac{\sum_i p_i}{k}\right)^k=:\widehat F(p) .\label{eq:envelope}
\end{align}
As a function of $\sum_i p_i$, the derivative of $\widehat F$ is $(1-\sum_i p_i/k)^{k-1}$, which is nonnegative and nonincreasing. This proves monotonicity and concavity. On a binary vector covering a level we have $\sum_i p_i\ge1$ and $F(p)=1$, so
\[
 \widehat F(p)\ge 1-(1-1/k)^k=a F(p).
\]
On the all-zero vector both sides vanish. Thus even if we use the concave bound in place of the actual coverage at the comparison centers, we retain a fraction $a$ of their saving.

Write $F_\lambda(y)$ and $\widehat F_\lambda(y)$ for the sums over all $(x,s)$ with $0\le s<\beta_x$, using the shifted entries of $y$. In particular $F_\lambda(w^*)=G_\lambda(c)$. We will use two linear tests. The first ensures that $\widehat F_\lambda(y)$ is large enough. The second ensures that replacing the estimates by actual centers preserves $F_\lambda(y)$.

\paragraph{Testing for underestimated savings.}
Let $T_i^\lambda$ be the gradient of $\widehat F_\lambda$ with respect to column $i$, at $y$. With the usual dot product on $\Omega_i$, concavity gives
\begin{equation}\label{eq:learnH}
 aG_\lambda(c)\le \widehat F_\lambda(w^*)\le \widehat F_\lambda(y)+\sum_i\langle w_i^*-y_i,T_i^\lambda\rangle .
\end{equation}
In particular, if the estimate is too low, some column has a large positive inner product. We can compute the test vector even though we do not know that inner product.

\paragraph{Testing a replacement.}
Process the indices in order. Just before choosing $v_i$, let $p$ consist of the already chosen columns $w_{jv_j}$ for $j<i$ and the estimates $y_j$ for $j\ge i$. Let $K_i^\lambda$ be the gradient of $F_\lambda$ with respect to column $i$ at $p$. Each coordinate measures the probability that the other columns leave the corresponding level uncovered. Let $p'$ be obtained from $p$ by replacing just $y_i$ by $w_{iv_i}$. At a single level, suppressing the point and the shifted level in each entry, we have
\begin{align*}
 F(p')-F(p)&=(1-y_i)\prod_{j\ne i}(1-p_j)-(1-w_{iv_i})\prod_{j\ne i}(1-p_j)\\
 &=(w_{iv_i}-y_i)\prod_{j\ne i}(1-p_j).
\end{align*}
Summing over levels gives $F_\lambda(p')-F_\lambda(p)=\langle w_{iv_i}-y_i,K_i^\lambda\rangle$. The next step starts with precisely $p'$. Summing these differences from the initial estimates $y$ to the chosen centers gives
\begin{equation}\label{eq:learnF}
 G_\lambda(v)= F_\lambda(y)+\sum_i\langle w_{iv_i}-y_i,K_i^\lambda\rangle .
\end{equation}
Here each $K_i^\lambda$ is computed with the prefix in effect at that step. We can exclude a candidate if it would lose too much on one of these tests.

More explicitly, at $(x,r)\in\Omega_i$ let $s=r+\lambda_i$. The two vectors have entries
\begin{align}
 T_i^\lambda(x,r)&=\one\{s<\beta_x\}\left(1-\frac{\sum_j y_j(x,s-\lambda_j)}{k}\right)^{k-1},\label{eq:tan}\\
 K_i^\lambda(x,r)&=\one\{s<\beta_x\}\prod_{j\ne i}(1-p_j(x,s-\lambda_j)).\label{eq:replace}
\end{align}
For $k=1$ every zeroth power here and above means one. Each coordinate $(x,r)$ affects just one level $s=r+\lambda_i$ at $x$. It contributes only if $s<\beta_x$, which accounts for the indicator. The tests in~\eqref{eq:tan} require only the estimates, and those in~\eqref{eq:replace} additionally require the earlier choices.

\paragraph{How many tests are needed?}
There could be far too many prices to enumerate separately for each center. The useful observation is that after fixing $i$, each other price enters the formula only through the difference $\lambda_j-\lambda_i$. As one difference increases, both the feasibility of a level and the probability that column $j$ misses it vary monotonically. We can therefore retain a few representative values of each difference. Appendix~\ref{app:tests} proves the following lemma.

\begin{lemma}\label{lem:tests}
For $0<\gamma<1$, at any step we can construct $(2k/\gamma)^{O(k)}$ test vectors in $[0,1]^{\Omega_i}$ for each of the families~\eqref{eq:tan} and~\eqref{eq:replace}. Each actual test is within $\gamma M$ in $\ell_1$ distance of some vector in the corresponding list. The construction takes polynomial time in $N,M,k$ per listed vector.
\end{lemma}
\subsection{Finding a Good Execution}\label{sec:updates}

We can afford a total error of $n$ in~\eqref{eq:allprices}. There are at most $2k$ inner products in~\eqref{eq:learnH} and~\eqref{eq:learnF} combined. Allowing an error of $\gamma M$ on each listed test and another $\gamma M$ for approximating the actual test gives $4k\gamma M=n$ if we set $\gamma=n/(4kM)$.

At a given collection of estimates the algorithm first constructs the lists $\mathcal T_i$ for~\eqref{eq:tan}. It then chooses centers in order. Upon reaching $i$ it constructs the list $\mathcal K_i$ for~\eqref{eq:replace} and gives the selection rule the subset
\begin{equation}\label{eq:offer}
 \{v\in V_i:\langle w_{iv}-y_i,u\rangle\ge-\gamma M\text{ for every }u\in\mathcal K_i\}.
\end{equation}
If this set is empty, end this attempt, keeping the tests already computed. If all choices are made, output the execution, including the subsets given to the rule. In either case, try the following updates in separate recursive calls.
\begin{enumerate}
\item For each $i$ and $u\in\mathcal T_i$, add $\gamma u$ to $y_i$.
\item For each index reached and $u\in\mathcal K_i$, subtract $\gamma u$ from $y_i$.
\end{enumerate}
In each call clip the changed entries to $[0,1]$ and sort each row of that column into nondecreasing order. Start the choices anew, keeping only the updated estimates. Allow $\lceil k/\gamma^2\rceil$ updates along a branch, still trying the choices at the last depth.

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Fix the centers $c_i$ and follow a correct guess of the refinement of Lemma~\ref{lem:freeze}. Consider an attempt in which no $c_i$ is excluded by~\eqref{eq:offer} and
\begin{equation}\label{eq:pass-test}
 \langle w_i^*-y_i,u\rangle\le\gamma M\qquad(i\in[t],\ u\in\mathcal T_i).
\end{equation}
Then every choice can be made. We first prove the saving guarantee for an arbitrary integral price vector $\lambda\ge0$. For example, take $u\in\mathcal T_i$ approximating $T_i^\lambda$ as in Lemma~\ref{lem:tests}. Since each entry of $w_i^*-y_i$ lies in $[-1,1]$,
\begin{align*}
 \langle w_i^*-y_i,T_i^\lambda\rangle
 &\le\langle w_i^*-y_i,u\rangle+\|T_i^\lambda-u\|_1\\
 &\le\gamma M+\gamma M=2\gamma M .
\end{align*}
For the chosen $v_i$, the same calculation with the sign reversed and~\eqref{eq:offer} gives $\langle w_{iv_i}-y_i,K_i^\lambda\rangle\ge-2\gamma M$. Hence
\begin{align*}
 aG_\lambda(c)&\le\widehat F_\lambda(y)+2k\gamma M &&\text{by \eqref{eq:learnH}}\\
 &\le F_\lambda(y)+2k\gamma M &&\text{by \eqref{eq:envelope}}\\
 &\le G_\lambda(v)+4k\gamma M &&\text{by \eqref{eq:learnF}}\\
 &=G_\lambda(v)+n .
\end{align*}
This proves~\eqref{eq:allprices} before we specify any loads.

Now fix any comparison assignment $A_i$ of cost $C_U\le2P$ and set $q_i=|A_i|$. Recall that $D$ records true costs and $C$ records rounded costs in units of $\eta$. Their respective upper bounds are $b$ and $B$. The assignment $A_i$ witnesses upper bounds on both $\Phi(B;\mathbf q)$ and $\Phi(C(c);\mathbf q)$. Using Lemmas~\ref{lem:interpolate} and~\ref{lem:freeze} in order gives
\begin{align*}
 \Phi(D(v);\mathbf q)
 &\le \eta\Phi(C(v);\mathbf q)\\
 &\le (1-a)\eta\Phi(B;\mathbf q)+a\eta\Phi(C(c);\mathbf q)+n\eta\\
 &\le (1-a)\sum_i\sum_{x\in A_i}\eta B_{xi}
       +a\sum_i\sum_{x\in A_i}\eta C_{xi}(c_i)+n\eta\\
 &\le (1-a)\left(\sum_i\sum_{x\in A_i} b_{xi}+n\eta\right)+a(C_U+21\delta P)+n\eta\\
 &\le (1-a)\sum_i\sum_{x\in A_i} b_{xi}+a C_U+30\delta P .
\end{align*}
The last line uses $n\eta=\delta P$. The minimizing assignment gives the sets $A'_i$ required by~\eqref{eq:strong}.

It remains to find such an attempt. If $c_i$ is excluded by~\eqref{eq:offer}, take the negative of a failing test in $\mathcal K_i$. If~\eqref{eq:pass-test} fails, take a violating test in $\mathcal T_i$ with its original sign. In either case the algorithm tries a direction $u$ satisfying $\langle w_i^*-y_i,u\rangle>\gamma M$ and $\|u\|_2^2\le|\Omega_i|\le M$. Only column $i$ changes, so the decrease in the total squared error $\sum_j\|w_j^*-y_j\|_2^2$ before clipping and sorting is
\begin{align*}
 \|w_i^*-y_i\|_2^2-\|w_i^*-y_i-\gamma u\|_2^2
 &=2\gamma\langle w_i^*-y_i,u\rangle-\gamma^2\|u\|_2^2\\
 &>2\gamma^2M-\gamma^2M=\gamma^2M .
\end{align*}
Clipping can only bring each entry closer to its target. Each target row is a string of zeros followed by ones. Swapping an inverted pair leaves the error unchanged if the two targets agree, and decreases it by twice the difference of the entries otherwise. Thus sorting preserves the progress. Since the initial error is at most $kM$, following a decreasing branch must reach a successful attempt within $\lceil k/\gamma^2\rceil$ updates.

The number of children per attempt is $(2k/\gamma)^{O(k)}$ by Lemma~\ref{lem:tests}. Since $1/\gamma=4kM/n=\poly(h,k,1/\delta)$, the number of attempts per refinement is $2^{\poly(h,k,1/\delta)}$. The initial refinements contribute a factor $(\poly(h,1/\delta)\log(2N))^{O(hk)}$. Using~\eqref{eq:absorb} gives the claimed running time.
\end{proof}

\paragraph{A stronger form.}
The same execution also satisfies an interpolation bound for arbitrary residual capacities. Let $\Phi(D;\mathbf u,q)$ be the minimum cost of serving any $q$ points of $U$ with upper bounds $\mathbf u$ on the loads. For all feasible choices with $\Phi(D(c);\mathbf u,q)\le2P$,
\begin{equation}\label{eq:stronger}
 \Phi(D(v);\mathbf u,q)\le(1-a)\Phi(b;\mathbf u,q)+a\Phi(D(c);\mathbf u,q)+30\delta P .
\end{equation}
Indeed, apply the upper-bound version of Lemma~\ref{lem:interpolate} and use separate optimal assignments for $b$ and $D(c)$ in the last calculation. In particular, the capacities and $q$ can depend on the centers returned. The simpler fixed-load statement will suffice below.

\section{Arbitrarily Many Outliers}\label{sec:outliers}

If we knew the optimal inliers, we could take them as $U$ and apply the preceding algorithms. Taking $U=X$ would also work if we could serve \emph{all} of $X$ cheaply with a few centers. An arbitrary number of outliers can make this impossible.

We start with $U=\varnothing$. We call the points in $U$ \emph{shared} since we assign them jointly after choosing the centers. Outside $U$ we let each center take its own \emph{private} points, reserving them as soon as we choose the center. A reservation may leave too few cheap points for a later center. In that case we try to identify a set of points that we should assign jointly, add it to $U$, and start over.

Two questions arise. How do we find such a set without knowing the optimal clusters? How many points should each center reserve when its load is also unknown? We answer them in turn.

\subsection{When to Enlarge the Shared Set}\label{sec:spares}

Fix an optimal assignment and let $g_i=|G_i|$ and $Z=X\setminus\bigcup_i G_i$. Suppose that some points of $G_i$ have already been taken by other centers. Each outlier within distance $R$ of $c_i$ can replace one such point at a cost of at most $R^\ell$, even if $c_i$ was full. Thus we can afford to lose about $\Delta/R^\ell$ points if there are enough outliers at this distance. A smaller radius allows more losses but may give too few replacements.

For each $i$, guess the first radius $R_i$ on the grid $2^j(P/n)^{1/\ell}$, $j\ge0$, at which
\[
 |Z\cap\B(c_i,R_i)| R_i^\ell\ge P .
\]
Stop at the first grid radius with $R_i^\ell\ge P$ and use it if the inequality never holds. There are $O(\log(2n))$ choices per index. Fix these radii throughout the search and let $s_i=\lfloor\Delta/R_i^\ell\rfloor$. We use $P$ in the stopping condition to obtain disjoint replacements for all clusters.

\begin{lemma}\label{lem:spare}
We have $f(Z\cap\B(c_i,R_i/2),c_i)\le P$ for each $i$. There are disjoint sets $F_i\subseteq Z\cap\B(c_i,R_i)$ with $|F_i|=2s_i$.
\end{lemma}
\begin{proof}
The cost bound follows from the preceding grid radius, or from $nR_i^\ell=P$ at the first radius. Choose the sets in increasing order of $s_i$. If $s_i>0$ then $R_i^\ell\le\Delta<P$, so the stopping inequality holds. Earlier sets have size at most $2s_i$ each. The number of available outliers in this ball is therefore at least
\begin{align*}
 |Z\cap\B(c_i,R_i)|-2(k-1)s_i
 &\ge P/R_i^\ell-2(k-1)s_i\\
 &=\frac{k}{\delta}\frac{\Delta}{R_i^\ell}-2(k-1)s_i
 \ge 2s_i .
\end{align*}
If $s_i=0$ take $F_i=\varnothing$.
\end{proof}

For the analysis, augment each $G_i$ to $J_i=G_i\cup F_i$. We still need to serve only $g_i$ points. Of the $2s_i$ extra points, $s_i$ will allow for earlier reservations and $s_i$ for rounding the number we ask the center to reserve. Thus $|J_i|=g_i+2s_i$. Since $s_iR_i^\ell\le\Delta$, the total cost satisfies
\begin{align}
 \sum_i f(J_i,c_i)&=\opt+\sum_i f(F_i,c_i)\notag\\
 &\le\opt+\sum_i2s_iR_i^\ell
 \le\opt+2k\Delta=\opt+2\delta P\le2P .\label{eq:reserve}
\end{align}
At a node with shared set $U$, split the augmented cluster into the points inside and outside $U$. The following quantities describe the comparison assignment.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
 & Points & Number & Cost at $c_i$\\
\midrule
Shared & $A_i=J_i\cap U$ & $a_i=|A_i|$ & $f(A_i,c_i)$\\
Private & $W_i=J_i\setminus U$ & $w_i=|W_i|$ & $f(W_i,c_i)$\\
\midrule
Total & $J_i=G_i\cup F_i$ & $g_i+2s_i$ & $f(J_i,c_i)$\\
\bottomrule
\end{tabular}
\end{center}
Two consequences will be used throughout the search. First, $g_i=a_i+w_i-2s_i$ is the load we must accommodate even though we have $2s_i$ additional points to choose from. Second, the remaining private cost $W=\sum_i f(W_i,c_i)$ can only decrease as $U$ grows. We use the first fact to choose how many points to reserve and the second to bound the search depth.

\paragraph{Finding a neighborhood.}
Call a point of $J_i$ near $c_i$ if its distance to $c_i$ is at most $R_i/32$. At most $b_i=2\cdot32^\ell P/R_i^\ell$ points of $J_i$ are farther away, by~\eqref{eq:reserve}. We will sometimes know a set $Y$ containing many points near $c_i$. More precisely, suppose
\begin{equation}\label{eq:many}
 |Y\cap\B(c_i,R_i/32)|R_i^\ell\ge\Delta/2 .
\end{equation}
We can enumerate a small family of neighborhoods, one of which contains $X\cap\B(c_i,R_i/32)$ and is contained in $X\cap\B(c_i,R_i/2)$. The first inclusion puts all near points of $J_i$ in $U$ at once. The second limits the cost of the outliers we add, by Lemma~\ref{lem:spare}.

Indeed, greedily take a maximal set of candidate centers satisfying~\eqref{eq:many} in place of $c_i$, at pairwise distances greater than $R_i/8$. For each such $y$ use the neighborhood $X\cap\B(y,R_i/4)$. By maximality some $y$ is within $R_i/8$ of $c_i$. For this $y$, the triangle inequality gives
\[
 \B(c_i,R_i/32)\subseteq \B(y,5R_i/32)\subseteq \B(y,R_i/4)
 \subseteq \B(c_i,3R_i/8)\subseteq \B(c_i,R_i/2).
\]
To count the neighborhoods, suppose $h$ centers serve $Y$ for cost at most $2hP$. The radius-$R_i/16$ balls about the selected candidates are disjoint. At most $h$ contain one of these centers. For each other $y$, all points counted in~\eqref{eq:many} at $y$ travel at least $R_i/16-R_i/32=R_i/32$. Their total cost is at least $|Y\cap\B(y,R_i/32)|(R_i/32)^\ell\ge\Delta/(2\cdot32^\ell)$. Hence the number selected is at most $h+2hP/(\Delta/(2\cdot32^\ell))$.

First use $Y=U$. If $a_i,w_i>2b_i$, more than $b_i$ near points of $J_i$ lie on each side of $U$. Thus~\eqref{eq:many} holds and one addition brings the remaining near points into $U$. Otherwise we may proceed under the assumption
\begin{equation}\label{eq:small}
 \min\{a_i,w_i\}\le 2b_i\qquad\text{for every }i .
\end{equation}

\paragraph{Conflicting reservations.}
Write $S$ for the set of points reserved so far in one run. If $|W_i\cap S|>s_i$ \emph{before} we choose a center for $i$, we say that the earlier reservations conflict with $i$. This is a condition in the analysis. The algorithm does not know $W_i$. The intersection persists until the end of the run, so it suffices to try the following additions using the final $S$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[paper]
 \foreach \pos in {0,8}{
 \begin{scope}[shift={(\pos,0)}]
 \draw[outer] (0,0) circle (2.03);
 \draw[ball] (0,0) circle (.95);
 \node[optcenter,label=above:$c_i$] at (0,0) {};
 \cloud[slate]{-1.12/.87,-1.01/-1.29,.33/-1.28,-.32/1.43,1.57/-.69,.82/.75,1.43/1.09,-.67/.98,-1.51/-.39}
 \draw[sea,->] (-.11,.08)--(-.82,.47);
 \node[sea,left] at (-.84,.51) {$R_i/32$};
 \end{scope}}
 \foreach \px/\py in {-.28/-.47,.4/-.55,.55/.37,.39/.08,-.55/-.11,.05/.73,1.67/.21,-1.30/-.77}{\crosspoint{\px}{\py}}
 \node[above] at (0,2.14) {Many near points};
 \node[below] at (0,-2.1) {Add a neighborhood of $c_i$.};
 \begin{scope}[shift={(8,0)}]
 \foreach \px/\py in {-.39/-.39,.57/.16,-.34/-1.16,1/-.84,1.39/.52,.69/1.44,-1.05/1.28,-1.68/-.73}{\crosspoint{\px}{\py}}
 \draw[rust,->] (.07,-.06)--(.91,-.76);
 \node[above] at (0,2.14) {Many far points};
 \node[below] at (0,-2.1) {Add the reserved set $S$.};
 \end{scope}
\end{tikzpicture}
\caption{Two ways to enlarge $U$. Crosses indicate points of $W_i$ already reserved. In the left case they help locate a ball containing every near point. In the right case each far cross removes more than $(R_i/32)^\ell$ from the remaining private cost. The dashed circles delimit the region shown.}\label{fig:conflict}
\end{figure}

Figure~\ref{fig:conflict} shows the two cases. A conflict implies
\[
 |W_i\cap S|\ge s_i+1=\lfloor\Delta/R_i^\ell\rfloor+1>\Delta/R_i^\ell .
\]
If at least half the intersection is near, then $|S\cap\B(c_i,R_i/32)|R_i^\ell\ge |W_i\cap S|R_i^\ell/2>\Delta/2$. This gives~\eqref{eq:many} for $Y=S$. Otherwise add all of $S$ to $U$. Writing $W_{\rm new}$ for the remaining private cost, we have
\begin{align*}
 W-W_{\rm new}
 &=\sum_j f(W_j\cap S,c_j)\\
 &\ge f(W_i\cap S,c_i)
 >\tfrac12|W_i\cap S|(R_i/32)^\ell>\Delta/(2\cdot32^\ell).
\end{align*}
Each selected neighborhood brings in all the near points of an index that still had a near point outside $U$. Since $U$ only grows, there are at most $k$ such steps. Every other step consumes more than $\Delta/(2\cdot32^\ell)$ of the initial cost $W\le2P$ from~\eqref{eq:reserve}. Thus the required depth is at most
\begin{equation}\label{eq:depth}
 D=k+\lceil4\cdot32^\ell P/\Delta\rceil .
\end{equation}

\subsection{How Many Points Should a Center Reserve?}\label{sec:requests}

At each node guess the private cost rounded up to a multiple of $\Delta$, namely $E_i=\Delta\lceil f(W_i,c_i)/\Delta\rceil$. We know neither the private set $W_i$ nor its size $w_i$, but we can determine how many points a given center can serve at this cost. Given the current reservations $S$, let
\[
 Q_i(v;S)=\max\{|B|: B\subseteq X\setminus(U\cup S),\ |B|\le u_v,\ f(B,v)\le E_i\},
 \qquad M_i(S)=\max_{v\in\F_i}Q_i(v;S).
\]
We can compute these counts by taking the cheapest available points in order. Whenever we reserve a specified number at $v$ we take that many cheapest available points.

We first try serving some clusters entirely outside $U$. Guess an ordered sequence of distinct indices, possibly empty. Starting with $S=\varnothing$, for each such $i$ choose a center attaining $M_i(S)$ and reserve $M_i(S)$ points. Denote the resulting set of reservations by $S_0$. For each remaining index we will guess a single number $p_i$ of private points to reserve.

\begin{lemma}\label{lem:request}
Assume~\eqref{eq:small}. Among $(2k/\delta)^{O(k)}$ guesses of the sequence and the numbers $p_i$, there is one for which each index in the sequence reserves at least $g_i$ points and the following holds. Either $S_0$ conflicts with a remaining index, or for every remaining $i$ and every $S\supseteq S_0$ with $|W_i\cap S|\le s_i$,
\begin{equation}\label{eq:request}
 (g_i-a_i)_+\le p_i<g_i,\qquad Q_i(c_i;S)\ge p_i .
\end{equation}
\end{lemma}
\begin{proof}
As long as some remaining index satisfies $M_i(S)\ge g_i$, choose one such index and make the reservation. The entire sequence, including when to stop, has at most $(k+1)^{k+1}$ possibilities. Assume $S_0$ causes no conflict with a remaining index.

For each remaining $i$, abbreviate $M_i=M_i(S_0)$. At least $(w_i-s_i)_+$ points of $W_i$ remain available. Their total cost at $c_i$ is at most $E_i$ and $u_{c_i}\ge g_i$. Thus
\[
 \min\{g_i,(w_i-s_i)_+\}\le M_i<g_i .
\]
In particular $w_i\le M_i+s_i$. Also $M_i<g_i\le a_i+w_i$. If $w_i\le2b_i$, its range is already short. Otherwise~\eqref{eq:small} gives $a_i\le2b_i$, whence $w_i>M_i-a_i\ge M_i-2b_i$. Combining the two cases gives
\begin{equation}\label{eq:windows}
 w_i\in[0,2b_i]\ \cup\ [M_i-2b_i,M_i+s_i].
\end{equation}
This is why we first tried to serve entire clusters privately. Even if $w_i$ is large, we now know it up to an additive error of order $b_i$.

The least private load we need is $(g_i-a_i)_+=(w_i-2s_i)_+$. Round it up to a multiple $p_i$ of $\max\{1,s_i\}$. If $s_i=0$, we take $p_i=w_i$ exactly. If $w_i\le2s_i$, we take zero. In the remaining case rounding adds less than $s_i$, so $p_i<w_i-2s_i+s_i=w_i-s_i$. In all cases
\[
 (g_i-a_i)_+=(w_i-2s_i)_+\le p_i\le(w_i-s_i)_+\le M_i<g_i .
\]
For each interval in~\eqref{eq:windows}, apply this rounding to both endpoints and enumerate all multiples between the rounded values. This gives $O(1+b_i/\max\{1,s_i\})=O(k/\delta)$ choices, since $\max\{1,s_i\}\ge\Delta/(2R_i^\ell)$. This includes $s_i=0$, when we guess the exact integer. For any later $S$ as in the statement the same available-point argument gives $Q_i(c_i;S)\ge p_i$.
\end{proof}

We can now specify the selection rule of Section~\ref{sec:loads}. The rule is given a subset of candidate centers, the guessed request $p_i$ and the current reservations $S$. Among the candidates in the given subset with $Q_i(v;S)\ge p_i$, choose one of largest capacity and reserve exactly $p_i$ points. If the subset contains $c_i$ and there is no conflict,~\eqref{eq:request} implies $u_{v_i}\ge u_{c_i}\ge g_i$. The remaining load satisfies
\begin{equation}\label{eq:load}
 q_i:=g_i-p_i\le a_i,\qquad p_i+q_i=g_i\le u_{v_i}.
\end{equation}
We never guess $g_i$ or $q_i$. They only describe a feasible assignment to the chosen centers. Figure~\ref{fig:request} gives an example.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[paper]
 \draw[ball] (0,0) circle (1.91);
 \fill[mist] (-1.76,.53) circle (1.26);
 \draw[outer] (-1.76,.53) circle (1.26);
 \node[above,slate] at (-2.23,1.71) {$U$};
 \node[optcenter,label=below right:$c_i$] at (0,0) {};
 \cloud{-1.37/1.03,-1.64/.08,-.88/.67,-.96/-.24}
 \cloud[sea]{-.31/1.42,.52/1.13,.87/.31,1.41/-.52,.18/-1.36,-.68/-1.07,-.28/-.62,.83/-.93,1.47/.49}
 \crosspoint{.11}{.58}\crosspoint{-.62}{-1.55}
 \node[above] at (.38,1.98) {$J_i$ has $11+2\cdot2=15$ points};
 \node[below] at (-.21,-2) {$a_i=4$, \ $w_i=11$, \ two taken earlier};
 \draw[->,thick,slate] (2.31,.06)--(5.49,.06);
 \node[align=center] at (3.9,.68) {$11-2s_i=7$};
 \node[align=center] at (3.9,-.47) {round up to $8$};
 \begin{scope}[shift={(8.43,0)}]
  \draw[ball] (0,0) circle (1.91);
  \fill[mist] (-1.76,.53) circle (1.26);
  \draw[outer] (-1.76,.53) circle (1.26);
  \node[above,slate] at (-2.23,1.71) {$U$};
  \node[selected,label=above right:$v_i$] at (.28,-.23) {};
  \cloud{-1.37/1.03,-1.64/.08,-.96/-.24}
  \cloud[sea]{-.08/1.10,.96/.57,1.44/-.15,.56/-1.2,-.58/-.83,.04/-.63,1.24/-.88,-.26/.24}
  \node[above] at (0,1.98) {load $g_i=11$ at $v_i$};
  \node[below] at (0,-2) {$3$ shared and $8$ private points};
 \end{scope}
\end{tikzpicture}
\caption{The two crosses are earlier reservations. Nine private points of $J_i$ are still available, so $c_i$ can take the rounded count $p_i=8$. At a replacement center of capacity at least eleven we need only three shared points. The two pictures show possible assignments, and the private points on the right may come from outside $J_i$.}\label{fig:request}
\end{figure}
\subsection{Choosing the Centers and Assigning the Shared Points}\label{sec:combine}

Algorithm~\ref{alg:search} describes the search. An addition of $Y$ means a recursive call on $U\cup Y$ if $Y\setminus U\ne\varnothing$. We pass the enlarged shared set to the child and discard all tentative assignments and choices of centers. The child uses the same initial guesses, including the radii $R_i$, and starts with all indices and no reservations. At depth $D$ we still evaluate the tuples but make no recursive calls.

\begin{algorithm}[ht]
\caption{Choosing centers and inliers}\label{alg:search}
\DontPrintSemicolon
\SetKwProg{Fn}{Procedure}{}{}
\Fn{$\mathrm{Search}(U)$}{
 Try adding each neighborhood found from $U$\;
 \ForEach{guess of the $E_i$ and the ordered sequence of indices}{
  Starting with no reservations, serve the indices in the sequence privately\;
  Save the chosen centers and reservations $S_0$\;
  Try adding $S_0$ and, separately, each neighborhood found from $S_0$\;
  \ForEach{guess of the $p_i$ and each run for the remaining indices}{
   Restore the saved choices and set $S\gets S_0$\;
   Choose centers as prescribed by the run, adding their private points to $S$\;
   Evaluate any complete tuple together with the saved centers\;
   Even if the run failed, try adding $S$ and each neighborhood from $S$ separately\;
  }
 }
}
For each initial guess call $\mathrm{Search}(\varnothing)$. Return the cheapest feasible assignment found\;
\end{algorithm}

A run chooses centers for the remaining indices. In each case below we use $C_U=\sum_i f(A_i,c_i)$ summed over these indices only. We describe the run assuming the guesses of Lemma~\ref{lem:request} and no conflict before a required choice.

\paragraph{With capacities.}
Guess the candidate sets of Lemma~\ref{lem:lists}. Apply Theorem~\ref{thm:uniform} with the selection rule following Lemma~\ref{lem:request}. Each attempt in Section~\ref{sec:updates} is a separate run, starting with $S_0$. If a nonempty subset has no candidate meeting the requirement, mark the run as failed and let the rule return arbitrary members for this and subsequent choices without making further reservations. This defines the rule on every nonempty subset.

Consider the execution guaranteed by the theorem. Since each subset contains $c_i$, a failed choice would imply a conflict by~\eqref{eq:request}. Otherwise, apply the theorem to the shared sets $A_i=J_i\cap U$. By~\eqref{eq:reserve} their total cost is at most $2P$. We obtain disjoint sets $A_i'\subseteq U$ of sizes $a_i$ at the cost in~\eqref{eq:capbound}.

Some of these sets may be larger than the residual capacities. For each $i$, keep any $q_i=g_i-p_i$ points of $A_i'$ and call this subset $A_i''$. This is possible by~\eqref{eq:load}, and
\begin{align*}
 p_i+|A_i''|&=p_i+(g_i-p_i)=g_i\le u_{v_i},\\
 \sum_i f(A_i'',v_i)&\le\sum_i f(A_i',v_i)\le \rho_\ell C_U+110\delta P.
\end{align*}
The private reservations lie outside $U$ and are pairwise disjoint. Keeping $g_i$ points for each index served entirely privately gives exactly $\sum_i g_i=m$ assigned points. This is why the algorithm can select the centers before it knows the residual loads.

\paragraph{Without capacities.}
Each index served entirely privately has contributed at least $g_i$ points to $S_0$. Summing below over the remaining indices, we therefore need to serve
\begin{align*}
 q:=\left(m-|S_0|-\sum_i p_i\right)_+
 &\le \left(\sum_i g_i-\sum_i p_i\right)_+\\
 &=\sum_i(g_i-p_i)\le\sum_i a_i
\end{align*}
points in $U$, where both the equality and the last inequality use~\eqref{eq:request}. In Lemma~\ref{lem:slots} allow precisely the candidates in $V_i$ with $Q_i(v;S)\ge p_i$, with zero penalties. Reserve $p_i$ points whenever we fill a slot. All these points stay reserved throughout the run, including those of slots that will not be selected. Thus any choice of one slot per index has disjoint private sets. Each $c_i$ is available whenever needed by~\eqref{eq:request}. Equation~\eqref{eq:greedytarget} gives shared cost at most $\rho_\ell C_U+110\delta P$. Earlier slots of $i$ itself count as earlier reservations for the next slot of $i$. If a slot cannot be filled, end the run and try the additions using the current $S$. Section~\ref{sec:fast} speeds up this case.

\paragraph{Approximation schemes.}
Suppose we can guess sets $V_i$ containing $c_i$ such that \emph{every} choice $v_i\in V_i$ has $\sum_i f(A_i,v_i)\le C_U+100\delta P$. Apply the largest-capacity rule once per index directly to $V_i$. We may assign any $q_i$ points of $A_i$ to $v_i$ by~\eqref{eq:load}. This argument works with either choice of capacities. We construct such sets in Section~\ref{sec:schemes}.

If there are no remaining indices, just evaluate the saved centers. We can always evaluate a complete tuple by optimizing the assignment of $m$ points from all of $X$ as in Section~\ref{sec:setting}. Thus the algorithm need not identify the comparison sets used in these arguments.

\begin{proposition}\label{prop:search}
Algorithm~\ref{alg:search} gives a $(\rho_\ell+\eps)$-approximation in general metrics. With the candidate sets in the third case it gives a solution of cost at most $\opt+120\delta P$.
\end{proposition}
\begin{proof}
Follow correct guesses. If~\eqref{eq:small} fails, add a neighborhood found from $U$. Otherwise use the sequence in Lemma~\ref{lem:request}. If $S_0$ conflicts with a remaining index, use an addition from $S_0$. If it does not, choose the $p_i$ in the lemma and follow the run specified above. Either we have the claimed shared assignment, or the reservations preceding some choice already conflict with its index. These points are still in $S$ at the end of that run, even if it failed. Thus one of the additions makes progress as in Section~\ref{sec:spares}. By~\eqref{eq:depth} we reach a successful tuple.

Write $\alpha=\rho_\ell$ in general metrics and $\alpha=1$ in the third case. Only one private reservation per index is used, even when the run filled several slots. The private sets are disjoint from $U$, and their total cost is at most $\sum_i E_i\le\sum_i(f(W_i,c_i)+\Delta)\le W+\delta P$. Here $W$ includes all indices, while $C_U$ counts only the remaining ones. The partition $J_i=A_i\cup W_i$ gives $C_U+W\le\sum_i f(J_i,c_i)\le\opt+2\delta P$ by~\eqref{eq:reserve}. After dropping any surplus, the cost is at most
\begin{align*}
 (\alpha C_U+110\delta P)+(W+\delta P)
 &\le \alpha(C_U+W)+111\delta P\\
 &\le \alpha\opt+(2\alpha+111)\delta P\\
 &\le(\alpha+\eps)\opt ,
\end{align*}
using $P\le2\opt$, $\alpha\le4$ and $\delta\le\eps/10^4$. For $\alpha=1$ the second line gives at most $\opt+120\delta P$.

It remains to bound the number of choices on this path. The original inliers in all added neighborhoods can be served by the optimal centers at cost at most $\opt$. Their outliers cost at most $P$ per neighborhood by Lemma~\ref{lem:spare}. Each set of reservations can be served by at most $kJ$ centers, with $J=1/\delta$ for Lemma~\ref{lem:slots} and $J=1$ otherwise. Each reservation costs at most $E_i\le\opt+2\delta P+\Delta\le2P$. At most $k$ neighborhood additions use the same $k$ optimal centers, at cost at most $\opt+kP$. At most $D$ previous sets of reservations and one current set use at most $kJ(D+1)$ additional centers, each at cost at most $2P$. Taking $h=3k+kJ(D+1)$ thus gives the required bound of $2hP$ for $U$ and for every set of reservations. The algorithm discards guesses that exceed these bounds. If $q>|U|$ in an uncapacitated run, we skip that run after trying the additions from $S_0$. On the path above, once the initial reservations cause no conflict we have $q\le\sum_i a_i\le|U|$.

The $E_i$ and Lemma~\ref{lem:request} contribute $(2k/\delta)^{O(k)}$ guesses per node. With hard capacities, Sections~\ref{sec:common} and~\ref{sec:capacity} bound the number of runs and children per node by $2^{\poly(k,1/\delta)}\log^{\poly(k,1/\delta)}(2N)$. We raise this bound to $D+1$ \emph{before} applying~\eqref{eq:absorb}. The work per run is polynomial in $N$ times a function of the parameters. This proves the claimed FPT bound with capacities. The same bound holds without capacities, where we next obtain a better dependence on $k$ and $\eps$.
\end{proof}

\section{A Faster Search Without Capacities}\label{sec:fast}

With capacities, being one point short at a full center can force a long reassignment. Without capacities we can make up a shortfall anywhere. We use this freedom in two steps. First we limit the cost of assigning each missing point. Then we observe that in Proposition~\ref{prop:search} the private cost $W$ has coefficient one, leaving $(\rho_\ell-1)W$ available for the missing points. If even this amount is insufficient, adding the reservations reduces $W$ by a constant fraction. This brings the depth down to $O(k+\log(2/\eps))$.

\subsection{Bounding the Cost of a Missing Point}\label{sec:localize}

Fix an optimum assigning the $m$ cheapest points to nearest centers and let $T$ be its largest assignment distance. Every point strictly closer than $T$ to any $c_i$ is an inlier. Guess $L\le T<2L$ together with $P$.

To do so efficiently, consider the bipartite graph on $X,\F$ with edges of length at most $u$. Increase $u$ until the $k$ largest components containing candidate centers contain at least $m$ points in total. Size counts points, and we take all such components if fewer than $k$ exist. At $T$ every optimal cluster lies in a single component containing its center. Hence the test holds by $T$. Conversely, opening one center per chosen component gives assignment distances at most $Nu$, since a simple path has fewer than $N$ edges of length at most $u$. Since $\opt>0$ this yields
\[
 0<u\le T\le \opt^{1/\ell}\le n^{1/\ell}Nu .
\] Sorting and binary search find $u$ in $O(n|\F|\log^2(2N))$ time. Try dyadic $L$ starting at $u$ through $n^{1/\ell}Nu$ and dyadic multiples $P$ of $L^\ell$ up to $2n(2L)^\ell$. There are $O(\log^2(2N))$ pairs.

\begin{lemma}\label{lem:localize}
With $(2k/\delta)^{O(k)}$ guesses we can choose centers and permanently assign points for some indices at total cost at most their original cost plus $\delta P$, serving at least their combined load without touching any remaining cluster. For every remaining $i$ we obtain a candidate set containing $c_i$ of diameter at most $16L$.
\end{lemma}
\begin{proof}
Guess $f(G_i,c_i)$ rounded up to a multiple of $\Delta$. Process the indices in order. For $i$, find a candidate center serving as many undeleted points as possible at this cost within distance $2L$. Repeat, excluding locations within $8L$ of previous trials for this index. The trials alone consume no points.

Consider the first trial $v$ within $8L$ of $c_i$ or farther than $4L$ from every remaining optimal center. Until this trial $c_i$ is available, so the trial count is at least $g_i$. In the first case restrict the candidates for $i$ to $\F\cap\B(v,8L)$. Otherwise open $v$ permanently and delete the points it serves. Indeed, if a deleted point $x$ belonged to another remaining $G_j$, then $d(v,c_j)\le d(v,x)+d(x,c_j)\le2L+T<4L$, a contradiction. Each earlier trial lay within $4L$ of some other remaining center. Two such trials near the same center would be at distance at most $8L$ from each other, contrary to the exclusion rule. Thus we need only guess one of the first $k$ trials and which action to take. The exclusions for one index never constrain trials for another. Summing the rounding errors gives $k\Delta=\delta P$.
\end{proof}

Write $Y$ for the undeleted points, $m'$ for the remaining demand and $F_0$ for the original cost of the indices served permanently. Stop if $m'\le0$. Otherwise $m'\le\sum_i g_i$ over the remaining indices. Use the restricted candidate sets as the $\F_i$ throughout the search.

For any tuple with one center from each $\F_i$, each point of each remaining $G_i$ is within $18L$ of the corresponding center. If we have assigned $m'-b$ points from $Y$, at least $b$ of these comparison points are unassigned. We can complete the assignment for at most $b\tau$, where $\tau=(18L)^\ell$, by taking the cheapest available points. This argument requires retaining a center for every remaining index, even one that serves very few points in the partial assignment.

\subsection{Paying for a Shortfall}

Run Algorithm~\ref{alg:search} on $Y$ with $J_i=G_i$ and $R_i=L$. No replacement points are needed. Restrict private assignments to distances at most $2L$, so $W_i$ remains an admissible comparison before reservations. In~\eqref{eq:many} reduce the right side to $\Delta/(2\cdot18^\ell)$. Each neighborhood used on the path of the proof lies in $\B(c_i,L/2)$ and consists entirely of original inliers. The proof of~\eqref{eq:small} still applies, and the bound on the number of neighborhoods increases by at most $18^\ell$.

Guess the initial sequence as in Section~\ref{sec:requests}. In the analysis choose indices with $M_i(S)\ge g_i$ until none remains. Unlike the permanent choices in Lemma~\ref{lem:localize}, these choices are made afresh at each node. Let $I$ be the indices left after the sequence. For any reservations $S$ extending $S_0$, define
\[
 b(S)=\sum_{i\in I}|W_i\cap S|.
\]
If $b(S_0)>3P/\tau$ we will use an addition from $S_0$. Otherwise, writing $B=2\cdot32^\ell P/L^\ell$, the argument for~\eqref{eq:windows} gives
\[
 w_i\in [0,2B]\cup[M_i(S_0)-2B,M_i(S_0)+3P/\tau]\qquad (i\in I).
\]
Indeed $c_i$ can still take $W_i\setminus S_0$, so
\[
 w_i-3P/\tau\le w_i-|W_i\cap S_0|\le M_i(S_0)<g_i=a_i+w_i .
\]
If $w_i>2B$, then $a_i\le2B$ by~\eqref{eq:small}, giving the lower endpoint of the second interval.

Round $w_i$ \emph{up} to a multiple $p_i$ of $\lceil\Delta/\tau\rceil$. The interval lengths divided by this step size are $O((B\tau+P)/\Delta)=O(k/\delta)$. The rounding cost stays small even when $\Delta/\tau<1$, because $w_i$ is an integer. In fact,
\[
 0\le\tau(p_i-w_i)\le\tau(\lceil\Delta/\tau\rceil-1)<\Delta .
\]
Since $p_i\ge w_i$ and $m'-|S_0|\le\sum_{i\in I}g_i$, the shared demand $q=(m'-|S_0|-\sum_{i\in I}p_i)_+$ is at most $\sum_{i\in I}(g_i-w_i)=\sum_{i\in I}a_i$.

In Lemma~\ref{lem:slots}, allow all candidates in $V_i$. When considering $v$ at current reservations $S$, use the penalty
\[
 \pi_i(v)=\tau(p_i-Q_i(v;S))_+ .
\]
Upon filling the slot reserve $\min\{Q_i(v;S),p_i\}$ points. For the final choice of slots, let $S_i$ denote the reservations just before the chosen slot of $i$ was filled. If we serve $q$ points jointly, the number still missing is at most
\begin{align*}
 &\left(m'-|S_0|-q-\sum_{i\in I}\min\{Q_i(v_i;S_i),p_i\}\right)_+\\
 &\qquad\le\sum_{i\in I}\big(p_i-\min\{Q_i(v_i;S_i),p_i\}\big)
 =\frac1\tau\sum_{i\in I}\pi_i .
\end{align*}
Here we used the definition of $q$ and disjointness of the private reservations. Thus the selected penalties pay for completion at cost $\tau$ per point.

We also need to bound the penalties of the comparison centers throughout the run. Let $S_f$ contain every reservation, including those of unselected slots. At each choice for $i$, all points of $W_i\setminus S_f$ are available at $c_i$ within distance $2L$ and cost $E_i$. Since $p_i\ge w_i$, we can take
\begin{align*}
 \pi_i(c_i)&=\tau(p_i-Q_i(c_i;S))_+\\
 &\le\tau(p_i-w_i+|W_i\cap S_f|)=:\pi_i^*,\\
 \sum_{i\in I}\pi_i^*&=\tau b(S_f)+\sum_{i\in I}\tau(p_i-w_i)
 \le\tau b(S_f)+\delta P .
\end{align*}

Write $C_U$ for the cost on $A_i$ with $i\in I$. In $W$ include the private costs of all indices after the permanent choices, including the initial sequence. Thus $F_0+C_U+W\le\opt$. Combining the permanent assignments of Lemma~\ref{lem:localize}, the private assignments and~\eqref{eq:greedytarget}, the completed solution costs at most
\begin{align*}
 &(F_0+\delta P)+(W+\delta P)+H(v)+\sum_{i\in I}\pi_i\\
 &\qquad\le F_0+W+2\delta P+\rho_\ell C_U+110\delta P+\sum_{i\in I}\pi_i^*\\
 &\qquad\le \rho_\ell\opt-(\rho_\ell-1)W+\tau b(S_f)+113\delta P .
\end{align*}
The second parenthesis in the first line bounds $\sum_i E_i$ since each private cost is rounded up by at most $\Delta$. We therefore achieve cost at most $\rho_\ell\opt+114\delta P\le(\rho_\ell+\eps)\opt$ whenever
\begin{equation}\label{eq:shortfall}
 \tau b(S_f)\le(\rho_\ell-1)W+\delta P .
\end{equation}

\paragraph{Depth.}
Suppose~\eqref{eq:shortfall} fails for $S=S_f$, or take $S=S_0$ if $b(S_0)>3P/\tau$. In either case $\tau b(S)>(\rho_\ell-1)W+\delta P$, since $W\le P$ and $\rho_\ell-1+\delta<3$. If at least half the $b(S)$ points are near, some index has at least $b(S)/(2k)$ near points in $S$. For that index,
\[
 |S\cap\B(c_i,L/32)|L^\ell\ge\frac{b(S)L^\ell}{2k}
 =\frac{\tau b(S)}{2k\cdot18^\ell}>\frac{\delta P}{2k\cdot18^\ell}=\frac{\Delta}{2\cdot18^\ell}.
\] Otherwise adding $S$ decreases $W$ by more than
\[
 \frac{b(S)}2(L/32)^\ell\ >\ \frac{(\rho_\ell-1)W+\delta P}{K},\qquad K=2(32\cdot18)^\ell .
\]
Since $\rho_\ell-1>1/2$, the new private cost satisfies
\begin{align*}
 W_{\rm new}+2\delta P
 &\le W+2\delta P-\frac{W/2+\delta P}{K}\\
 &=\left(1-\frac1{2K}\right)(W+2\delta P).
\end{align*}
After $j$ such additions we have $2\delta P\le W+2\delta P\le e^{-j/(2K)}(1+2\delta)P$. Thus $j\le2K\log((1+2\delta)/(2\delta))$. With at most $k$ neighborhood additions, depth $D=k+\lceil2K\log(2/\delta)\rceil$ suffices. We can use the same bound $h=3k+kJ(D+1)$ as in Proposition~\ref{prop:search}.

\paragraph{Running time.}
Each node has $(2k/\delta)^{O(k)}\log^{O(k)}(2N)$ runs and children. Finding the neighborhoods takes a scan of the points per candidate center and comparisons to the polynomially many centers selected so far, stopping if the bound is exceeded. Sorted point lists suffice for every private choice. For a fixed tuple of slots we can compute a marginal by scanning and sorting point costs, and $J^k$ tuples suffice. The number of levels is $D+1=O(k+\log(2/\eps))$. Thus the total time, including the initial guesses, is at most
\begin{align*}
 &\left((2k/\eps)^{O(k)}\log^{O(k)}(2N)\right)^{D+1} n|\F|\\
 &\qquad=(2k/\eps)^{O(k^2+k\log(2/\eps))}\log^{O(k^2+k\log(2/\eps))}(2N)\, n|\F| .
\end{align*}
Applying~\eqref{eq:absorb} proves the remaining bound in Theorem~\ref{thm:main}.

\section{A Common Approximation Scheme}\label{sec:schemes}

In a general metric our first choice of candidate sets loses a factor of $3^\ell$. The rest of Sections~\ref{sec:common} and~\ref{sec:capacity} is devoted to recovering part of this loss. In several metric spaces we can refine the sets until moving a center within its own set costs very little. The same refinement works with and without capacities, since we can then choose a center solely according to its capacity and the private points it can serve.

\begin{theorem}\label{thm:transfer}
Suppose $U$ can be served at cost at most $2hP$ by at most $h$ centers ignoring capacities. Suppose we can enumerate a family of candidate sets such that for every comparison assignment as in~\eqref{eq:comparison}, some choice of sets $V_i$ from the family satisfies
\begin{equation}\label{eq:swap}
 c_i\in V_i\quad\text{for every }i,\qquad
 \sum_i f(A_i,v_i)\le C_U+100\delta P\quad\text{for every }(v_1,\ldots,v_t)\in\prod_i V_i .
\end{equation}
If the family has size at most $g\log^g(2N)$ and can be constructed deterministically in time $gN^{O(1)}$, for $g$ depending only on $h,k,1/\delta$ and the metric parameters, then both objectives admit a deterministic FPT approximation scheme parameterized by $k,1/\eps$ and the metric parameters. Hard capacities and arbitrary outliers are allowed.
\end{theorem}
\begin{proof}
Intersect each guessed $V_i$ with $\F_i$. Use the third case in Section~\ref{sec:combine} with $h=3k+k(D+1)$, where $D$ is given in~\eqref{eq:depth}. Choosing one center per remaining index suffices. The number of children is bounded by a function of the parameters times a power of $\log(2N)$ depending on the parameters. Apply~\eqref{eq:absorb} after raising this bound to $D+1$. Proposition~\ref{prop:search} gives the approximation. With $z=0$ we may take $U=X$ immediately, and with $u_v=n$ all capacity tests are vacuous.
\end{proof}

Appendix~\ref{app:metrics} proves Theorem~\ref{thm:scheme} by comparing the distance vectors of candidate centers on annuli around the reference centers. We focus here on doubling metrics. In this case we can refine $V_i$ just by subdividing a ball. The geometry also lets us shorten the search and obtain the near-linear running time in Theorem~\ref{thm:geo}.

\subsection{Finding Candidate Centers in Doubling Metrics}\label{sec:heavy}

Consider a nested sequence of partitions into cells at dyadic scales $r$ from $8P^{1/\ell}$ down to the first scale at most $\delta P^{1/\ell}/(100kn)$. Each cell has diameter at most $r$ and a designated location in it. A ball of radius $Cr$ meets at most $(2+C)^{O(d)}$ cells at scale $r$. We describe how to construct these partitions in Section~\ref{sec:cells}. Fix $B=2^{O(d)}$ bounding both the number of cells meeting any ball of radius $10r$ and the number of children of a cell.

For a set of points $Y$, call a cell at scale $r$ \emph{heavy} at threshold $M$ if it contains at least $M/r^\ell$ points of $Y$. The next lemma is a geometric counterpart of Lemma~\ref{lem:ref}. Here we can find an entire small cell containing the unknown center.

\begin{lemma}\label{lem:heavy}
Suppose $h$ centers serve $Y$ for cost at most $2hP$. At a fixed scale at most $Bh+2hP/M$ cells are heavy at threshold $M$. From the heavy cells at threshold $\Delta/B$ we can enumerate
\[
 h(1+P/\Delta)(2/\delta)^{O(d)}
\]
cells of diameter at most $\delta r$ whose union contains every candidate center $c$ with $|Y\cap\B(c,r)|r^\ell\ge\Delta$, provided the level of scale at most $\delta r$ is available.
\end{lemma}
\begin{proof}
At most $Bh$ cells meet the radius-$r$ balls about the $h$ centers. Each other heavy cell costs at least $M$. For any $c$ in the statement, some cell meeting $\B(c,r)$ is heavy at threshold $\Delta/B$. Its designated location is within $3r$ of that of the cell containing $c$. From each heavy cell take all cells at the same level whose designated locations are within $4r$, and enumerate their descendants at the first scale at most $\delta r$. Packing gives $2^{O(d)}$ choices at the first level and $(2/\delta)^{O(d)}$ descendants per choice.
\end{proof}

\paragraph{Applying the lemma to a cluster.}
For $A_i\ne\varnothing$ let $s^\ell=(f(A_i,c_i)+\Delta)/|A_i|$ and take the scale $s\le r<2s$. By~\eqref{eq:mass}, $|U\cap\B(c_i,r)|r^\ell\ge\Delta$. The required finer level exists since $s\ge(\Delta/n)^{1/\ell}$. By Lemma~\ref{lem:heavy} one enumerated cell contains $c_i$, and every candidate center $v$ in it satisfies $d(v,c_i)\le2\delta s$. The same norm inequality as in Lemma~\ref{lem:lists} now gives
\begin{align}
 f(A_i,v)^{1/\ell}
 &\le f(A_i,c_i)^{1/\ell}+|A_i|^{1/\ell}d(c_i,v)\notag\\
 &\le f(A_i,c_i)^{1/\ell}+2\delta(f(A_i,c_i)+\Delta)^{1/\ell}\notag\\
 &\le (1+2\delta)(f(A_i,c_i)+\Delta)^{1/\ell} .\label{eq:cellcost}
\end{align}
For $A_i=\varnothing$ use all candidates. Raising~\eqref{eq:cellcost} to power $\ell$ and summing gives
\begin{align*}
 \sum_i f(A_i,v_i)&\le(1+2\delta)^\ell(C_U+k\Delta)\\
 &\le (1+5\delta)(C_U+\delta P)\le C_U+12\delta P ,
\end{align*}
using $C_U\le2P$. This proves~\eqref{eq:swap}. Over all scales we obtain at most $k^{O(1)}(2/\delta)^{O(d)}\log(2N)$ candidate sets for $h=O(k^2/\delta)$.

This already suffices for an FPT scheme. Theorem~\ref{thm:geo} requires more. Even a linear scan of the points for each of $(\log N)^k$ guesses would make the exponent of $\log N$ depend on $k$. We next give a search in which each step fixes one more center. Section~\ref{sec:geometry} implements each step without scanning the input.

\subsection{Locating a Center After a Conflict}\label{sec:locating}

Recall the augmented clusters $J_i$ of~\eqref{eq:reserve}. In a general metric an overlap with $J_i$ suggested points to add to $U$. In a doubling metric it tells us where to look for a center that can serve \emph{all of $G_i$} cheaply. We will apply Lemma~\ref{lem:heavy} twice. The reserved points first tell us roughly where $c_i$ is. This estimate already suffices for the far points of $G_i$. For the near points we use a second application within a neighborhood where we can bound the cost of all the outliers.

\begin{lemma}\label{lem:locate}
Suppose at most $k$ centers serve $S$ for cost at most $2P$. From $S$ we can enumerate $k^{O(1)}(2/\delta)^{O(d)}\log^2(2N)$ cells such that for every $i$ with $|J_i\cap S|>s_i$, one of these cells contains $c_i$ and satisfies
\begin{equation}\label{eq:locate}
 f(G_i,v)\le(1+100\delta)f(G_i,c_i)+3\Delta
 \quad\text{for every candidate center }v\text{ in the cell}.
\end{equation}
\end{lemma}
\begin{proof}
Let $T_i$ be the largest distance from $c_i$ to a point of $G_i$. Every outlier has distance at least $T_i$ from $c_i$. Otherwise we could exchange the outlier with a farthest point of $G_i$, decreasing the cost while preserving every load. In particular, this holds even if $c_i$ is full.

Set $L_i=\max\{T_i,R_i\}$. This radius has two useful properties,
\[
 J_i\subseteq\B(c_i,L_i),\qquad f(Z\cap\B(c_i,L_i/2),c_i)\le P .
\]
The first follows from the definition of $J_i$. For the second, if $L_i=T_i$ the inner ball contains no outliers, and otherwise Lemma~\ref{lem:spare} applies.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[paper]
 \draw[outer] (0,0) circle (2.29);
 \filldraw[ball] (0,0) circle (1.145);
 \draw[sea,->] (-.04,.10)--(-.26,2.275) node[pos=.77,right] {$L_i$};
 \node[optcenter,label=below right:$c_i$] at (0,0) {};
 \cloud{-.24/.16,.16/.21,-.22/-.15,.24/.27,-.24/.365,-.1/-.395,.79/.195,-.585/.195,-.635/-.535,.305/.84,.195/-.675,-1.39/.95,-1.41/-.73,1.84/-.4,-.61/1.85}
 \foreach \px/\py in {-.32/.80,-1.67/.04,.99/-1.39,1.54/.51,-.83/-1.61}{\crosspoint{\px}{\py}}
 \node[below] at (0,-2.34) {Find a first cell using reservations.};
 \draw[slate] (-.168,1.133)--(7.464,2.265) (-.168,-1.133)--(7.464,-2.265);
 \begin{scope}[shift={(7.8,0)}]
 \filldraw[ball] (0,0) circle (2.29);
 \filldraw[draw=sea,fill=white] (.02,-.01) circle (.97);
 \draw[outer] (0,0) circle (.245);
 \node[optcenter,label=below right:$c_i$] at (0,0) {};
 \cloud{-.48/.32,.32/.42,-.44/-.30,.48/.54,-.48/.73,-.2/-.79,1.58/.39,-1.17/.39,-1.27/-1.07,.61/1.68,.39/-1.35}
 \crosspoint{-.64}{1.60}
 \node[above] at (0,1.02) {$U$};
 \draw[slate,->] (-2.33,-.06) node[left,ink] {$r/32$}--(-.256,-.009);
 \node[right,sea] at (2.32,.32) {$L_i/2$};
 \node[below] at (0,-2.34) {Refine using the points of $U$.};
 \end{scope}
\end{tikzpicture}
\caption{Locating a center at two scales. The left picture shows $J_i$ inside the ball of radius $L_i$, with reserved points marked by crosses. On the right the inner ball is enlarged. The union $U$ of small cells, shown schematically in white, contains the ball of radius $r/32$. The first cell already gives small relative error outside $U$.}\label{fig:locate}
\end{figure}

We use the two properties in order, as shown in Figure~\ref{fig:locate}. Try every scale in Section~\ref{sec:heavy}. Consider $L_i\le r<2L_i$, which exists since $(P/n)^{1/\ell}\le L_i\le2P^{1/\ell}$. By the first property,
\[
 |S\cap\B(c_i,r)|r^\ell\ge |S\cap J_i|R_i^\ell>\Delta .
\]
Apply Lemma~\ref{lem:heavy} to $S$ at this scale. One enumerated cell $A$ contains $c_i$ and has diameter at most $\delta r$.

For each such $A$, with designated location $a$, take as $U$ all points in cells at scale $r/64$ whose designated locations are within $r/8$ of $a$. For the correct $A$,
\[
 X\cap\B(c_i,r/32)\subseteq U\subseteq X\cap\B(c_i,L_i/2).
\]
To check these inclusions, let $y$ be the designated location of the cell of $x$ at scale $r/64$. For the first inclusion use $d(x,y)\le r/64$ and $d(c_i,a)\le\delta r$. For the second also use $r<2L_i$. Explicitly,
\begin{align*}
 d(x,c_i)\le r/32&\quad\Longrightarrow\quad d(y,a)\le(1/64+1/32+\delta)r<r/8,\\
 d(y,a)\le r/8&\quad\Longrightarrow\quad d(x,c_i)\le(1/64+1/8+\delta)r<L_i/2 .
\end{align*} By the second property, the optimal centers serve all of $U$ at cost at most $2P$ ignoring capacities. We can therefore apply~\eqref{eq:cellcost} to $G_i\cap U$, enumerating all scales again. Intersect each resulting cell with $A$ and include $A$ itself for $G_i\cap U=\varnothing$. Nonempty intersections of nested cells are cells. Discard an individual neighborhood if it exceeds the bound on the number of heavy cells.

For one choice the resulting cell contains $c_i$, and every $v$ in it satisfies
\begin{align*}
 f(G_i\cap U,v)&\le(1+2\delta)^\ell(f(G_i\cap U,c_i)+\Delta),\\
 f(G_i\setminus U,v)&\le(1+32\delta)^\ell f(G_i\setminus U,c_i).
\end{align*}
Indeed, outside $U$ we have $d(x,c_i)>r/32$, so $d(x,v)\le d(x,c_i)+\delta r\le(1+32\delta)d(x,c_i)$. Adding the two costs gives
\begin{align*}
 f(G_i,v)
 &\le(1+32\delta)^\ell f(G_i,c_i)+(1+2\delta)^\ell\Delta\\
 &\le (1+100\delta)f(G_i,c_i)+3\Delta ,
\end{align*}
since $\ell\le2$ and $\delta\le10^{-4}$. Each application of Lemma~\ref{lem:heavy} uses $k^{O(1)}(2/\delta)^{O(d)}$ choices per scale, giving the claimed size.
\end{proof}

\paragraph{A search of depth $k$.}
We can now work directly with the original points. Guess once $E_i=\Delta\lceil f(J_i,c_i)/\Delta\rceil$ for each index. Neither $R_i$ nor $s_i$ is needed by the algorithm. By~\eqref{eq:reserve}, $\sum_i E_i\le\opt+3\delta P$. The integers $E_i/\Delta$ sum to at most $2P/\Delta=2k/\delta$. By padding to $k$ coordinates and counting weak compositions with one slack coordinate, there are at most $\binom{2k/\delta+k}{k}\le(e(2/\delta+1))^k$ possibilities.

Maintain a set $I$ of indices with centers $v_i$ already fixed, initially empty. On the branch of interest $u_{v_i}\ge g_i$ and~\eqref{eq:locate} holds for every $i\in I$. Each node performs the following steps.
\begin{enumerate}
\item Assign as many points as possible to the fixed centers at total cost at most
\[
 E(I)=(1+100\delta)\sum_{i\in I}E_i+3|I|\Delta .
\]
Let $S$ be the assigned points.
\item For each $i\notin I$ in order, choose a center in $\F_i$ that serves the largest number of points from $X\setminus S$ at cost at most $E_i$. This is $M_i(S)$ from Section~\ref{sec:requests} with $U=\varnothing$. Add the points served to $S$. If $|S|\ge m$, keep this assignment, dropping any excess.
\item Otherwise enumerate the cells of Lemma~\ref{lem:locate} from the final $S$. For each $i\notin I$ and each cell containing a member of $\F_i$, recurse separately, adding $i$ to $I$ and fixing a center of largest capacity in $\F_i$ in that cell.
\end{enumerate}
Only the centers fixed for $I$ persist. All assignments are recomputed in the child. In both assignment steps, at cost bound $E$ we allow the algorithm to return any feasible assignment serving at least the maximum count achievable under $E$, at cost at most $(1+\delta)E+5\Delta$. This small increase will let us work with approximate distances.

\begin{proposition}\label{prop:short}
On correct initial guesses, the search serves $m$ points at cost at most $\opt+130\delta P$ at depth at most $k$.
\end{proposition}
\begin{proof}
The first step can serve the original clusters of the fixed indices. Indeed $u_{v_i}\ge g_i$, and~\eqref{eq:locate} gives
\begin{align*}
 \sum_{i\in I}f(G_i,v_i)
 &\le (1+100\delta)\sum_{i\in I} f(G_i,c_i)+3|I|\Delta\\
 &\le (1+100\delta)\sum_{i\in I} E_i+3|I|\Delta=E(I).
\end{align*}
It thus serves at least $\sum_{i\in I}g_i$ points, possibly different ones. There is one call for all of $I$ and one for each remaining index. Using the allowed error per call and then $\sum_iE_i\le\opt+3\delta P$, we bound their combined cost by
\begin{align*}
 &(1+\delta)\left(E(I)+\sum_{i\notin I}E_i\right)+5(k+1)\Delta\\
 &\qquad\le(1+\delta)\left((1+100\delta)\sum_i E_i+3k\Delta\right)+10k\Delta\\
 &\qquad\le(1+102\delta)(\opt+3\delta P)+3(1+\delta)\delta P+10\delta P\\
 &\qquad\le\opt+130\delta P\le2P .
\end{align*}
If fewer than $m$ points are served, some index $i\notin I$ took fewer than $g_i$. Immediately before choosing this center, more than $s_i$ points of $J_i$ must have been reserved. Otherwise $c_i$ could have taken $g_i$ of the available points of $J_i$ since $|J_i|=g_i+2s_i$ and $f(J_i,c_i)\le E_i$. Hence $|J_i\cap S|>s_i$ also for the final $S$. Lemma~\ref{lem:locate} gives a cell containing $c_i$ in which we can fix a new center satisfying~\eqref{eq:locate} with capacity at least $u_{c_i}$. Each step fixes one more center. Once all are fixed the first step alone suffices.
\end{proof}

We use disjoint $\F_i$ for hard capacities. Without capacities repeated openings can simply be merged. The proof also applies with $z=0$, when $J_i=G_i$ and every $s_i$ is zero.

\section{Near-Linear Time in Doubling Metrics}\label{sec:geometry}

The search of Section~\ref{sec:locating} uses two assignment problems. At fixed centers we can optimize by a flow computation if we first combine points with identical costs. The more difficult problem is to \emph{find} a center after some points have been reserved. The best center can change with each reservation, and even listing the remaining points could take linear time per node.

Consider the candidates in one small cell. They have almost identical distances to far points, so we can compute the contribution of those points once for the entire cell. For nearby points the candidates may differ substantially. We precompute how many nearby points each candidate can serve at each cost bound. What information about the reservations must we retain to use this table? We will show that just the \emph{number} of nearby reserved points suffices whenever the cost of serving all of them is small. Only a few cells fail this test, and we subdivide those cells.

\subsection{Scales and Cells}\label{sec:cells}

\paragraph{Finding $P$.}
Use a stretch-two spanner on the distinct input locations~\cite[Theorem 5.3]{hmp}. At threshold $u$ keep edges of length at most $u$. In each component, order its centers by capacity and record the additional number of its points that can be served by taking successive centers there, as in the zero-cost test. The sum of the $k$ largest contributions is the maximum number served within components. It is nondecreasing under merges. Let $u$ be the first threshold at which this number reaches $m$. If $T$ is the largest assignment distance in an optimum, then $u\le2T$, since every edge on a spanner path of length at most $2T$ survives at that threshold. Conversely, component diameters are at most $Nu$, so
\[
 (u/2)^\ell\le\opt\le n(Nu)^\ell .
\]
Sorting and binary search suffice and $O(\log(2N))$ guesses for $P$ remain. In Euclidean space we can sort the locations separately along each coordinate, grouping consecutive coordinates with gaps at most $u$. Use the tuple of coordinate groups as the component identifier. These partitions also coarsen and each component has diameter at most $\sqrt d Nu$. The test holds at $T$ with supplied centers. For unrestricted centers use the points alone and the prescribed capacities as described in Section~\ref{sec:continuous}.

\paragraph{Hierarchy.}
Write $r_j=2^{-j}\cdot 8P^{1/\ell}$ and stop the main levels at the first $H$ with $r_H\le\delta P^{1/\ell}/(100kn)$. Set $\theta=\delta/100$ and $p=\lceil\log_2(1/\theta)\rceil$. Build through level $H+p$. Use nested cells of diameter at most $r_j$ with one designated location per cell. Besides the bounds in Section~\ref{sec:heavy}, we require that at each level pairs of locations within $20r_j$ can be listed in $2^{O(d)}N\log^{O(1)}(2N)$ time.

In a doubling metric take cuts of the net-tree of Har-Peled and Mendel~\cite[Proposition 2.2 and Theorem 3.1]{hmp}. Cut at net scale a sufficiently small constant times $r_j$. The covering and separation bounds give diameter at most $r_j$ and separation $\Omega(r_j)$ between cut representatives. The subtrees give nested cells, allowing identical cuts at consecutive levels. For the pair lists use a constant-separation well-separated pair decomposition of the representatives~\cite[Section 5]{hmp}. Choose separation large enough that both sides of a pair representing a distance of at most $20r_j$ have diameter less than the cut separation. They must then be singletons. These constructions take the stated time in expectation. We use the distance oracle on distinct locations, with coincident labels linked to their common location.

In $\R^d$ use half-open cubes of side $r_j/\sqrt d$ and their midpoints. Sort the occupied cube indices. Neighbor offsets have Euclidean length at most $20\sqrt d$ in grid units. Their number is $2^{O(d)}$ by enclosing the disjoint unit cubes in a ball of radius $21\sqrt d$ and using the unit ball volume bound $(C/\sqrt d)^d$. Recursive coordinate enumeration prunes prefixes of excessive norm. Each remaining prefix extends by zeros to a counted vector. This implements the construction deterministically on a real RAM with square roots and floor. Both constructions satisfy all packing requirements by iterating the doubling bound or by the same volume calculation. In the rest of the section write
\[
 M=k^{O(1)}(2/\delta)^{O(d)}\log^{O(1)}(2N).
\]
By a bound of this form we always mean absolute constants in the exponents. In particular a fixed polynomial in quantities of this form still has this form.

\subsection{Representing the Assignment Costs}\label{sec:hist}

Order the points by a depth-first traversal of the forest of cells, with an arbitrary order within bottom cells. Order the candidate centers separately by the same rule. The labels in each cell form an interval in each order. At a main level call two cells neighbors when their designated locations are at distance at most $8r_j$. A pair of neighboring cells has neighboring parents, since each parent has diameter at most $2r_j$ and the designated locations may be taken within the cells. For Euclidean cubes all their midpoints also lie in the respective parent cubes.

We define upper estimates $\bar d(x,v)$ for all distances from points to candidate centers. Pairs in nonneighboring top cells are omitted, with cost $+\infty$. These distances exceed $6r_0$ and cannot occur in an assignment of cost at most $2P$. If $j\ge1$ is the first main level at which the two cells cease to be neighbors, let $x',v'$ be their designated locations at level $j+p$ and set $\bar d(x,v)=d(x',v')+2r_{j+p}$. For pairs still neighboring at $H$ set $\bar d(x,v)=10r_H$. When the cells first separate at level $j$, their designated locations are more than $8r_j$ apart. Hence $d(x,v)>8r_j-2r_j=6r_j$. Since $r_{j+p}\le\theta r_j$, the two changes of location give
\begin{align*}
 d(x,v)&\le d(x',v')+2r_{j+p}=\bar d(x,v)\\
 &\le d(x,v)+4r_{j+p}\le d(x,v)+4\theta r_j
 \le(1+\theta)d(x,v).
\end{align*}
For the remaining pairs $d(x,v)\le10r_H$. Even if all $n$ points use these pairs, the total estimated cost for them is at most
\[
 n(10r_H)^\ell\le n\left(\frac{\delta P^{1/\ell}}{10kn}\right)^\ell
 =\frac{\delta P}{10k}\left(\frac{\delta}{10kn}\right)^{\ell-1}\le\Delta .
\]
Thus an assignment of true cost $C\le2P$ has estimated cost
\begin{equation}\label{eq:snap}
 C\le\bar C\le(1+\theta)^\ell C+n(10r_H)^\ell\le(1+\delta)C+\Delta .
\end{equation}
Here $(1+\theta)^\ell\le1+\delta$ since $\theta=\delta/100$.

\begin{lemma}\label{lem:intervals}
For each candidate center, its finite estimated costs are constant on at most $M$ disjoint point intervals. For a cell $A$ at main level $j$, let $\mathcal N(A)$ consist of all points in its neighboring cells at level $j$, including $A$. For all centers in the same level-$(j+p)$ descendant of $A$, estimated costs outside $\mathcal N(A)$ agree.
\end{lemma}
\begin{proof}
At the first nonneighboring level $t$ the point cell is a child of a neighbor of the parent of the center's cell. There are $2^{O(d)}$ possibilities at each level. Split each into its $p$-level descendants, at most $(2/\delta)^{O(d)}$ by packing. Each is an interval with one cost. The last neighbors need just one interval per cell. These lists can be produced by looking up neighbors, children and descendants in the stored hierarchy. A point outside $\mathcal N(A)$ is omitted or first separates at $t\le j$. Its cost depends only on the center ancestor at level $t+p\le j+p$, proving the second assertion.
\end{proof}

\paragraph{Assigning points to the fixed centers.}
For the first step of the search, take the common refinement of the interval lists of the centers chosen so far by sorting their endpoints, including the gaps. Use a transportation network in which each resulting interval supplies its number of points and each chosen center has its prescribed capacity. Use only finite arcs. Binary search for the maximum count with minimum estimated cost at most $(1+\delta)E(I)+\Delta$. There are $O(kM)$ intervals and $O(k^2M)$ arcs. A strongly polynomial minimum-cost flow algorithm~\cite{orlin} therefore runs within the bound $M$, even for large supplies. The count is at least the one achievable at true cost $E(I)$ by~\eqref{eq:snap}, since $E(I)\le2P$ on the correct guesses. An integral flow gives an assignment because labels in an interval have identical estimated costs. Within each interval take a prefix and split it according to the flow. Compare complete solutions by their estimated cost after dropping any surplus. Keep a description of the best one until the end, when a scan expands it to individual points. All witness cost bounds below hold for the estimates themselves, so this comparison preserves the guarantee.

\subsection{Choosing a Center After Reservations}\label{sec:query}

In the second step we are given a residue class $\F_i$, a set $S$ of reserved points and a cost bound $E_i$. We seek a center in $\F_i$ maximizing $Q_i(v;S)$ with $U=\varnothing$, subject to the allowance in Proposition~\ref{prop:short}. An individual label replaces the residue class in the unrestricted Euclidean problem. We exploit two properties of $S$. It has a short description by intervals, and at most $k$ centers serve it for cost at most $2P$.

\paragraph{Changes to the available points.}
In any interval of constant cost a witness takes a prefix of the available points. Marking such a prefix unavailable amounts to marking one initial segment, including holes already unavailable. Each cost description used below has at most $M$ intervals, each in a single top cell. A reservation therefore adds at most $M$ intervals to $S$. Store their union as sorted disjoint intervals, retaining top-cell boundaries. The first assignment and at most $k$ subsequent reservations therefore introduce only $O(kM)$ endpoints, which we absorb in the bound $M$.

We will need all the heavy cells for $S$ and also for each of the neighborhoods $U$ in Lemma~\ref{lem:locate}. Each of these sets is a union of at most $M$ intervals. At every level preprocess the ordered nonempty point cells for range maximum queries on their original counts, for example with a binary segment tree. For each interval only its two boundary cells may be partially included. Count these explicitly by intersections with the entire union, removing duplicates. For ranges of fully contained cells recursively report the maximum and split to either side until the maximum is below threshold. Reporting the full cells costs $O(\log(2N))$ time per reported cell or initial range. The boundary calculations take at most a fixed polynomial in $M$. Enforce the bound of Lemma~\ref{lem:heavy} separately for $S$ and each $U$, with $h=k$. The remaining steps of Lemma~\ref{lem:locate} only need neighbor and descendant lists and tests of cell containment. Skip levels at which a required finer level is absent. Such levels cannot witness a correct choice by the lower bounds on the scales in the proofs. Store a maximum-capacity center in each cell for each occurring prime and residue, using sorted dictionaries. All this preprocessing fits~\eqref{eq:pretime} below.

\paragraph{When do the unavailable points matter?}
Consider a main cell $A$ at level $j$. Every $v\in A$ and $x\in \mathcal N(A)$ satisfy $\bar d(x,v)\le12r_j$. Indeed $d(x,v)\le10r_j$, and the first separation, if any, is at a finer level. Write $s_A=|S\cap \mathcal N(A)|$. We process $A$ directly whenever
\begin{equation}\label{eq:light}
 s_A(12r_j)^\ell\le\Delta .
\end{equation}
The key observation is that we can add \emph{all} the unavailable local points to any local assignment at a cost of at most $\Delta$, even when they lie in many different cells. This will allow us to subtract $s_A$ from a precomputed count. The order of these two operations matters, as we show below.

For example, suppose the six local costs are $1,1,1,1,2,2$ and the second and last points are reserved. Four available points cost five. Looking up the count at cost five and subtracting two would give only $4-2=2$. If we first allow the cost of \emph{both} reserved points, the count at cost eight is six. Subtracting two now recovers all four available points. This calculation ignores capacity until we have removed the reserved points.

If~\eqref{eq:light} fails, distribute the $s_A$ unavailable points among the at most $B$ neighbors. One neighbor contains at least $s_A/B>\Delta/(12^\ell Br_j^\ell)$ such points. Thus it is heavy for $S$ at threshold $\Delta/(12^\ell B)$. By Lemma~\ref{lem:heavy} there are at most $B(Bh+2\cdot12^\ell BhP/\Delta)$ cells containing candidates that fail the test at any one level. Here $h=k$ by Proposition~\ref{prop:short}. At level $H$ every cell passes by $n(12r_H)^\ell\le\Delta$.

\paragraph{Precomputation.}
For every candidate center $v$ in a main cell $A$ at level $j$ and each integer $0\le b\le\lceil3P/\Delta\rceil+5$, compute $L_v(b)$, the largest number of points in $\mathcal N(A)$ that $v$ can serve for estimated cost at most $b\Delta$, ignoring $u_v$ and all reservations. This table depends on $A$ but is computed before any reservations. Intersect the intervals of Lemma~\ref{lem:intervals} with $\mathcal N(A)$ and take points in increasing cost order, breaking ties in the point order.

For each prime, group the candidates by their level-$(j+p)$ descendant and residue. For each such group and $b$, store the centers sorted by capacity, with suffix maxima of $L_v(b)$ and a maximizing center. This answers whether any center of capacity at least $u$ has $L_v(b)\ge t$, returning a witness. Each center belongs to one group per level and prime. There are $\poly(k,\log(2N))$ primes. The total work and storage are at most
\begin{equation}\label{eq:pretime}
 k^{O(1)}(2/\delta)^{O(d)}N\log^{O(1)}(2N).
\end{equation}

\paragraph{A query on one group.}
Suppose~\eqref{eq:light} holds. Let $L_{\rm ext}(b)$ be the maximum number of available points outside $\mathcal N(A)$ that can be served for estimated cost at most $b\Delta$, ignoring capacity. Compute it using any center in the group. By Lemma~\ref{lem:intervals} this is common to the entire group. Intersect the intervals with the current available set and the complement of $\mathcal N(A)$, and sort by cost. Let $e=\lceil(1+\delta)E_i/\Delta\rceil+4$. For each candidate $v$ in the group consider the count before imposing its capacity, given by
\begin{equation}\label{eq:split}
 \widehat Q_i(v)=\max_{0\le b\le e}\big\{ (L_v(b)-s_A)_++L_{\rm ext}(e-b)\big\}.
\end{equation}

\begin{lemma}\label{lem:subtract}
For $E_i\le2P$ and every $v$ in the group, $\min\{u_v,\widehat Q_i(v)\}\ge Q_i(v;S)$. We can serve this many available points at $v$ for estimated cost at most $(1+\delta)E_i+5\Delta$.
\end{lemma}
\begin{proof}
First, $\widehat Q_i(v)$ has an available witness costing at most $e\Delta\le(1+\delta)E_i+5\Delta$. Indeed remove unavailable points from a maximizing local prefix and take the first $(L_v(b)-s_A)_+$ survivors in its cost order. Combine them with the external choice. The local witness can be recovered from the interval lists at a single reported center.

Conversely, fix an available set attaining $Q_i(v;S)$ at true cost at most $E_i$. Split it into local points $B_{\rm loc}$ in $\mathcal N(A)$ and external points $B_{\rm ext}$. Let $c_{\rm loc}$ and $c_{\rm ext}$ be their estimated costs. By~\eqref{eq:snap},
\[
 c_{\rm loc}+c_{\rm ext}\le(1+\delta)E_i+\Delta .
\]
Temporarily add all $s_A$ reserved local points. They cost at most $\Delta$ by~\eqref{eq:light} and are disjoint from $B_{\rm loc}$. For the local table choose $b=\lceil(c_{\rm loc}+\Delta)/\Delta\rceil$. This leaves enough for the external points, since
\begin{align*}
 b+\lceil c_{\rm ext}/\Delta\rceil
 &\le (c_{\rm loc}+c_{\rm ext})/\Delta+3\\
 &\le (1+\delta)E_i/\Delta+4\le e .
\end{align*}
The local table ignores capacities, so it can count the extra points even if $v$ was full. Substituting this split into~\eqref{eq:split} gives
\begin{align*}
 \widehat Q_i(v)
 &\ge (L_v(b)-s_A)_++L_{\rm ext}(e-b)\\
 &\ge (|B_{\rm loc}|+s_A-s_A)_++|B_{\rm ext}|=Q_i(v;S).
\end{align*}
Since $Q_i(v;S)\le u_v$, imposing capacity now preserves the inequality.
\end{proof}

\paragraph{Finding the best center in the group.}
For given $u,t$ we test $u_v\ge u$ and $\widehat Q_i(v)\ge t$ simultaneously by trying the $e+1$ splits. For a split with $L_{\rm ext}(e-b)<t$ require $L_v(b)\ge s_A+t-L_{\rm ext}(e-b)$ in the suffix maximum query. Otherwise only capacity matters. Binary search with $u=t$ therefore finds the maximum of $\min\{u_v,\widehat Q_i(v)\}$ over the group. Recover a witness for the winning split and truncate it to this count, first taking local points and then external points, each in its prescribed order.

\paragraph{Covering the queried centers.}
For each top cell meeting $S$, mark every neighboring top cell that contains a candidate center. There are at most $M$ marked cells since each stored interval lies in one top cell. Starting at each marked cell, subdivide whenever~\eqref{eq:light} fails. Otherwise process its level-$(j+p)$ groups. Each subdivided cell has at most $B$ children. The bound on failures per level implies that at most $M$ cells are visited, including the terminal cells. Enforce this bound also on incorrect branches. Each test uses only neighbor lists and intersections with stored intervals.

For every unmarked top cell the local unavailable count is zero and there are no finite external costs. Precompute, for each prime, residue and $e$, the best value of $\min\{u_v,L_v(e)\}$ per top cell and sort the cells in decreasing order of this value, storing a witness. We need only the first unmarked entry, which takes at most one more probe than the number of marked cells. This avoids a scan over the entire input. All choices break ties consistently.

\subsection{Unrestricted Euclidean Centers}\label{sec:continuous}

Suppose each of at most $k$ labeled centers can be placed anywhere in $\R^d$ and has its own prescribed capacity. Several centers may occupy the same location. Taking all capacities equal to $n$ gives unrestricted uncapacitated clustering. We can use the largest capacities first, relabeling an optimal solution accordingly.

To apply the coordinate threshold test, group just the points. For each group and subset of labels, the maximum count served is the smaller of its size and the sum of those capacities. Only the $k$ largest groups are needed, since at most $k$ groups receive a label and a smaller one can always be replaced by a larger unused one. Process these groups in order by dynamic programming on the subset of labels used, trying all disjoint additions and maximizing the served count. There are $3^k$ pairs of disjoint subsets, so this costs $3^k\poly(k)$ per test after finding the largest groups. Without capacities it suffices to sum the sizes of the $k$ largest groups. At $2T$ each optimal cluster belongs to one group, and each used label can be placed at a point of its group for the converse. Test zero separately in this way. Thus $O(\log(2dn))$ guesses suffice for $\opt\le P_0\le2\opt$.

At dyadic radii from $(\delta P_0/(kn))^{1/\ell}$ through the first one above $4P_0^{1/\ell}$, enumerate a grid covering the radius-$r$ ball of each point to distance $\delta r$. The volume and enumeration argument of Section~\ref{sec:cells} gives $n(2/\delta)^{O(d)}\log(2kn/\delta)$ locations. Give each label its own copy of the candidate set and use these copies directly in place of residues. For each optimal cluster choose a radius between $r_i^*$ and $2r_i^*$ where $(r_i^*)^\ell=(f(G_i,c_i)+\delta P_0/k)/|G_i|$. Some point of the cluster is within $r_i^*$ of $c_i$, so a grid point is within $2\delta r_i^*$. Each label may move independently to its grid point without changing any load. Applying~\eqref{eq:cellcost} with $\Delta=\delta P_0/k$ gives
\begin{align*}
 \opt_{\rm grid}&\le\sum_i(1+2\delta)^\ell(f(G_i,c_i)+\delta P_0/k)\\
 &\le(1+2\delta)^\ell(\opt+\delta P_0)\\
 &\le(1+2\delta)^3\opt\le(1+8\delta)\opt .
\end{align*}
Let $\opt_{\rm grid}$ be the minimum cost with these candidate sets. We have $\opt\le\opt_{\rm grid}\le(1+8\delta)\opt$, so one of $P_0,2P_0$ lies between $\opt_{\rm grid}$ and $2\opt_{\rm grid}$. Guess the number of nonempty clusters in an optimum on the grid. Since every label has the same candidate locations, we may use the labels of largest capacities for these clusters. The search and assignment operations now apply unchanged.

\begin{proof}[Running time for Theorem~\ref{thm:geo} with hard capacities]
The preprocessing bound is~\eqref{eq:pretime}, up to the logarithmic number of guesses for the global scale. We enumerate the prime, residues and costs $E_i$ once. This takes $(2k/\delta)^{O(k)}\log^{O(k)}(2N)$ choices. For each, the search of Proposition~\ref{prop:short} has depth at most $k$. The work per node and the number of children are both of the form $M$ by Lemma~\ref{lem:locate} and the preceding implementation. Apart from preprocessing and expanding the answer, the time is therefore
\[
 k^{O(k)}(2/\delta)^{O(dk)}\log^{O(k)}(2N)
 \le k^{O(k)}(2/\delta)^{O(dk)}\sqrt{N}
 \le k^{O(k)}(2/\delta)^{O(dk)}+N .
\]
For the first inequality use $x^u e^{-x/2}\le(2u/e)^u$ at $x=\log(2N)$ and $u=O(k)$. The extra factor $(2u/e)^u$ is $k^{O(k)}$ up to a constant to the power $k$. For the second inequality use $2ab\le a^2+b^2$ with $b=\sqrt N$. In unrestricted Euclidean space the grid and additional label copies multiply the size by at most $k(2/\delta)^{O(d)}\log(2kn/\delta)$, absorbed in~\eqref{eq:pretime}. The dynamic program for the initial test takes $3^k\poly(k)$ operations per threshold after the coordinate sort and scan. Its contribution fits the same bounds. Finally if $k\le\log(2N)$ the polynomial in $k$ in~\eqref{eq:pretime} is absorbed in the logarithm, and otherwise $N\le e^k$ so all preprocessing fits the additive term. Including discretization, the factor is at most $(1+8\delta)(1+260\delta)\le1+\eps$ by Proposition~\ref{prop:short}. Randomness affects only the preprocessing time in doubling metrics.
\end{proof}

\section{Singly Exponential Dependence on \texorpdfstring{$k$}{k} Without Capacities}\label{sec:single}

We prove the second bound of Theorem~\ref{thm:geo}. In the search of Section~\ref{sec:locating}, a conflict helps us choose one additional center. Even trying $k$ possibilities at each step would give $k^k$ choices. We will choose several centers together by enumerating \emph{sets} of centers. If the number of candidates is $k(2/\delta)^{O(d)}$, the number of subsets of size at most $k$ is only $(2/\delta)^{O(dk)}$.

There are two obstacles. First, there could be many distant groups of outliers, each looking like a cluster we might want to keep. We can afford to inspect all these groups during preprocessing, but we cannot run an exponential algorithm on each of them. Second, even in one small region, discretizing the distances at all scales might introduce a factor of $\log N$ in the number of candidates per center. We handle the first obstacle by comparing how many points different regions can serve. For the second, we bound the number of scales at which a region needs additional candidates.

\subsection{Which Cells Do We Need to Keep?}\label{sec:retained}

We use the partitions and estimated distances of Sections~\ref{sec:cells} and~\ref{sec:hist}. Recall that for any assignment of true cost $C\le 2P$, its estimated cost satisfies
\begin{equation}\label{eq:singleestimate}
 C\le\bar C\le(1+\delta)C+\Delta,\qquad \Delta=\delta P/k .
\end{equation}
Also recall the bound $M=k^{O(1)}(2/\delta)^{O(d)}\log^{O(1)}(2N)$. Each center has a description of its estimated costs by at most $M$ intervals in the point order. We will spend $MN$ time on preprocessing. All subsequent operations on a single choice of centers must take time at most $M$, with possibly different absolute constants in this bound.

We keep just one candidate at each location, since coincident centers may be merged. Point labels retain their multiplicities. Fix an optimum assigning the $m$ cheapest points to nearest centers. As in Section~\ref{sec:localize}, let $T$ be its largest assignment distance. Every point strictly closer than $T$ to an optimal center is an inlier. Since
\[
 P/(2n)\le\opt/n\le T^\ell\le\opt\le P,
\]
we can guess a dyadic scale $L$ of the hierarchy with $L\le T<2L$ using $O(\log(2n))$ choices. Use the cells at scale $L/32$. Keep as vertices of a graph the cells containing candidates. For each such cell $C$ choose a candidate $a_C$ in it. Join two cells if $d(a_C,a_{C'})\le6L$. By packing, the maximum degree $D$ is $2^{O(d)}$.

We associate two sets of points with $C$. Let $A_C=X\cap\B(a_C,L/4)$. Let $Y_C$ be the union of the point sets of the cells at scale $L/32$ whose designated locations are within $3L$ of $a_C$. Use the same designated location for a point cell in all these tests, whether or not it contains candidates. The sets $Y_C$ have three useful properties.
\begin{enumerate}
\item Each $Y_C$ is a union of $2^{O(d)}$ intervals in the point order by packing.
\item Nonadjacent distinct cells have disjoint sets $Y_C$. Indeed a common point cell would have its designated location within $3L$ of both representatives.
\item If $c_i\in C$ then $G_i\subseteq Y_C$. For $x\in G_i$, the distance from $a_C$ to the designated location of the cell of $x$ is at most $L/32+T+L/32<3L$.
\end{enumerate}
The graph and the descriptions of all $Y_C$ can be constructed within the preprocessing bound. For example, use the pair enumeration in Section~\ref{sec:cells} with distance threshold $200(L/32)$ instead of $20(L/32)$, then test the required distances. The larger constant covers the displacement to the chosen candidates $a_C$.

\paragraph{Ranking cells.}
For each integer $0\le b\le\lceil 2P/\Delta\rceil$ compute
\[
 Q_C(b)=\max_{v\in\F\cap C}\max\big\{|B|: B\subseteq Y_C,\ \textstyle\sum_{x\in B}\bar d(x,v)^\ell\le b\Delta\big\}.
\]
Store a maximizing center and a description of the points it serves. For each $v$, intersect its intervals with $Y_C$, sort by estimated cost and use prefix sums of counts and costs. Thus all the tables take time at most $MN$. For each $b$ retain the first $k(D+1)$ cells in nonincreasing order of $Q_C(b)$, or all cells if fewer exist. Write $\mathcal C$ for the union of the retained cells over the different values of $b$, viewed as a set of vertices. In particular,
\[
 |\mathcal C|\le k(D+1)(\lceil 2k/\delta\rceil+1).
\]

\begin{lemma}\label{lem:ranking}
There is a choice of at most $k$ cells in $\mathcal C$ with the following assignment of the optimal clusters.
\begin{enumerate}
\item For $c_i$ in a retained cell, keep $G_i$ at $c_i$.
\item For each other cluster, use one stored choice serving at least $|G_i|$ points at estimated cost at most $(1+\delta)f(G_i,c_i)+2\Delta$. Its cell is distinct from and nonadjacent to every other chosen cell.
\end{enumerate}
In particular, no point is assigned twice.
\end{lemma}
\begin{proof}
Keep all the retained cells containing optimal centers. Consider the remaining clusters one at a time. For the cluster with center in $C\notin\mathcal C$ let
\[
 b_i=\left\lceil\frac{(1+\delta)f(G_i,c_i)+\Delta}{\Delta}\right\rceil .
\]
By~\eqref{eq:singleestimate} and $G_i\subseteq Y_C$,
\[
 Q_C(b_i)\ge |G_i|,\qquad b_i\Delta\le(1+\delta)f(G_i,c_i)+2\Delta\le2P .
\]
All $k(D+1)$ cells retained at $b_i$ have at least this count. The cells already chosen and their neighbors exclude at most $(k-1)(D+1)$ of them. Choose any of the remaining cells and its stored assignment. Its points are disjoint from all earlier assignments, and subsequent choices avoid its neighbors as well. The assignments for the original centers that we kept are mutually disjoint since the original clusters form a partition of the inliers.
\end{proof}

Call a cell \emph{active} if it contains an original optimal center. All references to optimal clusters below refer to the original assignment, before any replacements in Lemma~\ref{lem:ranking}. We must still handle several active cells near each other and possibly several centers in one cell. We will compute a set of candidates for every $C\in\mathcal C$ before we decide which cells to use. The guarantees on this set are needed only for active cells.

\subsection{Reference Centers for the Points Near a Cell}\label{sec:cellref}

Fix an active cell $C$. For any $c_i\in C$ we have
\begin{align}
 d(x,c_i)&\le L/4+L/32<T &&(x\in A_C),\notag\\
 d(x,c_i)&> L/4-L/32>L/5 &&(x\notin A_C).\label{eq:innerouter}
\end{align}
Consequently every point of $A_C$ is an inlier, although it may be assigned to a center outside $C$. For $G_i\setminus A_C$ any movement of $c_i$ by $O(\delta L)$ gives small relative error. We need finer control on $G_i\cap A_C$.

We adapt the growing balls of Lemma~\ref{lem:ref} to the set $A_C$. Two details are important. We use all of $\F$ when finding reference centers, since points of $A_C$ may be served from other cells. We will also bound the reference cost separately for the part of each optimal cluster in $A_C$. This avoids multiplying the approximation error by the number of overlapping neighborhoods.

\begin{lemma}\label{lem:localreference}
For each retained cell $C$ we can construct $R_C\subseteq\F$ containing $a_C$ or certify that $C$ is inactive. For every active retained $C$ and every nonempty $B=G_i\cap A_C$,
\begin{equation}\label{eq:localref}
 f(B,R_C)\le64\big(f(B,c_i)+\Delta\big).
\end{equation}
Over all active retained cells,
\begin{equation}\label{eq:sumref}
 \sum_C\left(|R_C|+\frac{f(A_C,R_C)}{\Delta}\right)\le k+65(D+1)(k+P/\Delta) .
\end{equation}
The construction takes at most $MN$ time.
\end{lemma}
\begin{proof}
For every $v\in\F$, take the least $r_v$ with
\[
 |\{x\in A_C:\bar d(x,v)\le r_v\}|\,r_v^\ell\ge\Delta .
\]
Skip $v$ if it has no finite estimated distance to $A_C$. Process the remaining candidates in increasing order of $r_v$, selecting $v$ if it is farther than $4r_v$ from all previous selections. Add $a_C$ after this scan.

For $B=G_i\cap A_C\ne\varnothing$, apply~\eqref{eq:mass} with the estimated distances, using only that points outside the estimated ball cost more than its radius raised to power $\ell$. This gives
\begin{align*}
 |B|r_{c_i}^\ell
 &\le \sum_{x\in B}\bar d(x,c_i)^\ell+\Delta\\
 &\le (1+\delta)f(B,c_i)+2\Delta .
\end{align*}
The selection rule gives $d(c_i,R_C)\le4r_{c_i}$ in the true metric. Thus
\begin{align*}
 f(B,R_C)
 &\le 2f(B,c_i)+2\cdot4^\ell |B|r_{c_i}^\ell\\
 &\le (2+32(1+\delta))f(B,c_i)+64\Delta
 \le64(f(B,c_i)+\Delta).
\end{align*}

Let $h_C$ be the number of clusters meeting $A_C$ and let $F_C=\sum_i f(G_i\cap A_C,c_i)$. The true balls of radii $2r_v$ about selected candidates are disjoint. At most $h_C$ contain a center serving $A_C$. In every other ball the points counted at $r_v$ have true distance at most $r_v$ from $v$, since $\bar d$ is an upper bound. They therefore contribute at least $\Delta$ to $F_C$. Including $a_C$ and summing~\eqref{eq:localref} gives
\[
 |R_C|\le1+h_C+F_C/\Delta,\qquad
 f(A_C,R_C)\le64(F_C+h_C\Delta).
\]
If $x\in G_i\cap A_C$, nearest-center assignment gives $d(x,c_i)\le9L/32$ by~\eqref{eq:innerouter}. Hence $d(a_C,c_i)\le17L/32$. In particular $C$ equals or is adjacent to the cell of $c_i$ in the original graph. Indeed the representative of the cell containing $c_i$ is at most $L/32$ farther away. There are at most $D+1$ such cells per $i$. Thus, summing only over active retained cells, $\sum_C h_C\le (D+1)k$ and $\sum_C F_C\le (D+1)\opt$. It follows that
\begin{align*}
 \sum_C\left(|R_C|+\frac{f(A_C,R_C)}{\Delta}\right)
 &\le \sum_C\left(1+65h_C+65F_C/\Delta\right)\\
 &\le k+65(D+1)(k+P/\Delta).
\end{align*}

We can afford one scan of $X$ per retained cell to find $A_C$. Store prefix counts of membership in $A_C$ in the point order. For each candidate, count the members in each of its cost intervals in constant time per interval. Sorting the finite costs gives $r_v$ by the calculation in Lemma~\ref{lem:ref}, using multiplicities. If the construction would require more than $1+k+P/\Delta$ centers, stop and declare $C$ inactive. This cannot happen for an active cell. The total time is bounded by $MN$ since $|\mathcal C|$ and the number of comparisons per candidate are bounded by $M$.
\end{proof}
\subsection{Which Scales Need More Candidates?}\label{sec:annuli}

Fix a retained cell $C$ and abbreviate $A=A_C$, $R=R_C$. Suppose we replace a candidate $v$ by a nearby reference center $a$. Points very close to $a$ can only benefit. Points far from $v$ see little relative change in cost. The only points that might suffer a large increase are in an intermediate annulus about $a$. We add candidates at this scale only if there are enough such points, or if moving to $a$ would take us too far from $v$.

\begin{lemma}\label{lem:smallset}
For each retained cell $C$ with a reference set we can compute a set $V_C\subseteq\F$ of size at most
\begin{equation}\label{eq:setsize}
 (2/\delta)^{O(d)}\left(|R_C|+f(A_C,R_C)/\Delta\right).
\end{equation}
For every $v\in\F\cap C$ some $v'\in V_C$ has $d(v,v')\le3\delta L$ and, for every subset $B\subseteq A_C$,
\begin{equation}\label{eq:localmove}
 f(B,v')\le(1+10\delta)f(B,v)+10\delta f(B,R_C)+\Delta .
\end{equation}
The total preprocessing time for all retained cells is at most $MN$.
\end{lemma}
\begin{proof}
Include $R$ in $V_C$. We want to group nearby reference centers together at each scale. Order $R$ by starting with an arbitrary member and repeatedly appending a member farthest from those already chosen. For each dyadic $r=2^jL$, $j\in\mathbb Z$, let $Q_r$ be the shortest nonempty prefix covering $R$ to distance $r/8$. Then $Q_{2r}\subseteq Q_r$, and the members of $Q_r$ have pairwise distances greater than $r/8$.

For any $v\in(\F\cap C)\setminus R$ take $r\le d(v,R)<2r$. We have $r\le L/32$ since $a_C\in R$. Some $a\in Q_r$ is within $r/8$ of a nearest reference center to $v$. Hence
\[
 r\le d(v,R)\le d(v,a)\le d(v,R)+r/8<3r .
\]
For each $r\le L/32$ and each $a\in Q_r$ form the annulus
\[
 A(a,r)=\{x\in A:r/2\le d(x,a)\le6r/\delta\}.
\]
Mark the pair $(a,r)$ if
\begin{equation}\label{eq:annulusmark}
 r\ge\delta L \qquad\text{or}\qquad |A(a,r)|(6r/\delta)^\ell>\Delta .
\end{equation}
For each marked pair include in $V_C$ a maximal subset of $\F\cap C\cap\B(a,3r)$ with pairwise distances greater than $\delta r$. It has size $(2/\delta)^{O(d)}$ by packing and covers this set to distance $\delta r$.

\paragraph{Cost of moving the center.}
If $(a,r)$ is marked, choose the covering candidate $v'$ within $\delta r$ of $v$. For $x\in A$, write $t_x=d(x,R)$. Since $r\le d(v,R)\le d(x,v)+t_x$,
\begin{align*}
 d(x,v')&\le d(x,v)+\delta r\le(1+\delta)d(x,v)+\delta t_x,\\
 d(x,v')^\ell
 &\le (1+2\delta)^{\ell-1}\big((1+\delta)d(x,v)^\ell+\delta t_x^\ell\big)\\
 &\le (1+10\delta)d(x,v)^\ell+10\delta t_x^\ell .
\end{align*}
The second line follows by convexity with weights $(1+\delta)/(1+2\delta)$ and $\delta/(1+2\delta)$. Summing over $B$ suffices.

If $(a,r)$ is unmarked, take $v'=a$, so $d(v,v')<3r<3\delta L$. For $d(x,v)\ge3r/\delta$ the new distance is at most $(1+\delta)d(x,v)$. For a closer point whose cost increases we have
\begin{align*}
 r&\le d(v,a)\le d(x,v)+d(x,a)<2d(x,a),\\
 d(x,a)&\le d(x,v)+d(v,a)<3r/\delta+3r\le6r/\delta .
\end{align*}
Thus all such points lie in $A(a,r)$. Even their entire new cost is at most $\Delta$ by~\eqref{eq:annulusmark}. This proves~\eqref{eq:localmove}, including the case $v\in R$ where we keep $v$.

\paragraph{Counting marked pairs.}
The first condition in~\eqref{eq:annulusmark} accounts for at most $O(|R|\log(2/\delta))$ pairs. For the second condition, we would like to charge each marked pair to the reference cost on its annulus. This works unless the annulus contains a point very close to another reference center. Figure~\ref{fig:annulus} illustrates the alternatives.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[paper]
 \foreach \x in {0,7.85}{
  \begin{scope}[shift={(\x,0)}]
   \begin{scope}
    \clip (-2.73,-1.54) rectangle (2.73,1.58);
    \fill[meadow] (-2.73,-1.54) rectangle (2.73,1.58);
    \filldraw[draw=sea,line width=.75pt,fill=white] (-.53,-.04) circle (.86);
   \end{scope}
   \draw[->,sea] (-.61,.03)--(-1.18,.52);
   \node[above left,sea] at (-1.16,.52) {$r/2$};
   \node[optcenter,label=below:$a$] at (-.53,-.04) {};
   \cloud[slate]{-.28/.48,-.02/-.21,-.95/-.34}
   \cloud{-2.31/-.37,-2.12/1.06,-.92/-1.25,-.43/.99,1.99/-.73,2.26/.72,1.11/-1.07,.60/.08,.19/.94,-1.75/-.72}
  \end{scope}}
 \node[above] at (0,1.62) {$t_x\ge r/4$ throughout the annulus};
 \node[above] at (7.85,1.62) {$t_x<r/4$ somewhere in the annulus};
 \node[client] (x) at (1.4,.40) {};
 \node at (1.4,1.11) {$x$};
 \draw[outer] (1.4,.40) circle (.43);
 \draw[slate,->] (1.48,.35)--(1.75,.15);
 \node[right] at (1.74,.045) {$r/4$};
 \draw[outer] (9.25,.40) circle (.43);
 \node[client] (z) at (9.25,.40) {};
 \node at (9.25,1.11) {$x$};
 \node[selected,label=below right:$a'$] (b) at (9.49,.26) {};
 \draw[rust,thick] (z)--(b);
 \draw[densely dashed,ink] (7.42,-.02)--(9.00,.34);
 \node[below] at (0,-1.62) {Charge the reference cost in the annulus.};
 \node[below] at (7.85,-1.62) {One of $a,a'$ leaves the prefix.};
\end{tikzpicture}
\caption{Counting marked pairs $(a,r)$. The shaded region shows the inner part of $A(a,r)$, with the outer boundary at $6r/\delta$ beyond the picture. The dashed ball about $x$ has radius $r/4$. On the left no reference center is closer than $r/4$ to $x$. On the right the nearby reference center is itself a member $a'$ of $Q_r$. At a coarser scale at least one of $a,a'$ leaves the prefix.}\label{fig:annulus}
\end{figure}

First consider an annulus containing $x$ with $t_x<r/4$. Some $a'\in Q_r$ satisfies $d(x,a')<r/4+r/8=3r/8$. Since $d(x,a)\ge r/2$, we have $a'\ne a$ and
\[
 d(a,a')\le d(a,x)+d(x,a')<6r/\delta+3r/8<12r/\delta .
\]
Let $p=\lceil\log_2(128/\delta)\rceil$. The separation in $Q_{2^pr}$ is greater than $2^pr/8\ge16r/\delta$, so at least one of $a,a'$ belongs to $Q_r\setminus Q_{2^pr}$. At scale $r$, each such member accounts for at most $(2/\delta)^{O(d)}$ possible $a$ by packing within distance $12r/\delta$. By nesting, a member can disappear from the prefixes only once as the scale increases, and is counted in at most $p$ differences. Thus
\[
 \sum_{r\le L/32}|Q_r\setminus Q_{2^pr}|
 =\sum_{r\le L/32}(|Q_r|-|Q_{2^pr}|)\le p|R| .
\]

For every remaining marked pair satisfying the second condition, all points of the annulus have $t_x\ge r/4$. Consequently
\begin{align*}
 \sum_{x\in A(a,r)} t_x^\ell
 &\ge |A(a,r)|(r/4)^\ell\\
 &= (\delta/24)^\ell |A(a,r)|(6r/\delta)^\ell
 > (\delta/24)^\ell\Delta .
\end{align*}
A point counted here has $r/4\le t_x\le6r/\delta$, so it occurs at only $O(\log(2/\delta))$ scales. At each scale at most $(2/\delta)^{O(d)}$ members of $Q_r$ lie within $6r/\delta$ of it. Summing the last display therefore bounds the number of these pairs by $(2/\delta)^{O(d)}f(A,R)/\Delta$. Multiplying the number of marked pairs by the size of a covering set gives~\eqref{eq:setsize}.

\paragraph{Construction time.}
Once $r<\delta L$ and $n(6r/\delta)^\ell\le\Delta$, neither condition can hold at this or any smaller scale. The proof still applies to a candidate whose scale is below this cutoff, since it uses a reference center. As $L^\ell\le P$ and $\Delta=\delta P/k$, only $O(\log(2kn/\delta))$ scales need inspection. For each $a\in Q_r$ one scan counts the points in the annulus and a greedy scan constructs the covering set when needed. Even for an inactive cell there are at most $|R|$ pairs per scale, with $|R|\le1+k+P/\Delta$ by the stopping rule. All scans together take at most $MN$ time.
\end{proof}

\paragraph{What the local guarantees give us.}
For a retained optimal center $c_i\in C$, use Lemma~\ref{lem:smallset} to choose $v_i'\in V_C$. On $B=G_i\cap A_C$, Lemma~\ref{lem:localreference} gives
\begin{align*}
 f(B,v_i')
 &\le (1+10\delta)f(B,c_i)+10\delta f(B,R_C)+\Delta\\
 &\le (1+650\delta)f(B,c_i)+(1+640\delta)\Delta .
\end{align*}
For the remaining points of $G_i$,~\eqref{eq:innerouter} gives $d(x,c_i)>L/5$, so that
\[
 d(x,v_i')^\ell\le(d(x,c_i)+3\delta L)^\ell
 \le(1+15\delta)^\ell d(x,c_i)^\ell\le(1+31\delta)d(x,c_i)^\ell .
\]
Combining the bounds and using $\delta\le10^{-4}$ yields
\begin{equation}\label{eq:wholemove}
 f(G_i,v_i')\le(1+650\delta)f(G_i,c_i)+2\Delta .
\end{equation}
This calculation uses the reference cost only on $B$. Overlap between different $A_C$ affects the number of candidates in~\eqref{eq:sumref}, but each point is charged only once in~\eqref{eq:wholemove}.

\subsection{Choosing the Components and the Centers}\label{sec:color}

Restrict the graph to the retained cells $\mathcal C$ of Section~\ref{sec:retained}. Recall that two different cells are adjacent if their representatives are at distance at most $6L$. The cells chosen in Lemma~\ref{lem:ranking} are still unknown. We want to consider their connected components separately, since components that have no edges between them have disjoint sets of points $Y_C$.

Color the retained vertices red or blue as in Figure~\ref{fig:components}. We need one coloring in which the at most $k$ chosen vertices are red and all their other neighbors are blue. There are at most $Dk$ prescribed blue vertices. We use the following consequence of the cover-free families of Bshouty and Gabizon~\cite[Theorem~1]{cover}. For $r<s$, on a ground set of size $u\ge r+s$ one can list two-colorings so that for any disjoint subsets of sizes $r,s$ some coloring makes the first red and the second blue. A sufficient bound on the construction time is $\binom{r+s}{r}^{O(1)}\poly(u)$.

Use $r=k$ and $s=(D+2)k$. Add $r+s$ dummy vertices so we can extend either prescribed set to the required size, leaving all other real vertices unconstrained. With $D=2^{O(d)}$, the binomial factor satisfies
\[
 \binom{r+s}{r}=\binom{(D+3)k}{k}
 \le\left(\frac{e(D+3)k}{k}\right)^k=2^{O(dk)} .
\]
Thus the time to list the colorings is $2^{O(dk)}\poly(|\mathcal C|+k)$.
Any red component that contains a chosen vertex can leave the chosen set only through a neighbor that we required to be blue. Thus for the desired coloring, every red component meeting the chosen vertices consists entirely of chosen vertices. In particular, each new cell introduced in Lemma~\ref{lem:ranking} forms a singleton component. Other red components may be ignored by the algorithm.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[paper]
 \fill[meadow] (0,0) circle (1.81) (2.56,.45) circle (1.81);
 \draw[sea] (0,0) circle (1.81) (2.56,.45) circle (1.81);
 \filldraw[fill=sand,draw=rust] (9.29,-.08) circle (1.81);
 \cloud{-.36/.12,-.67/.39,-.53/-.14,.06/.6,.88/-.86,-1.01/.76,1.42/.14,.44/-.2,2.09/.63,2.39/-.29,2.83/.71,3.23/.49,3.64/1.19,3.12/-.39,1.11/.86,9.62/-.51,9.91/-.09,10.33/-.42,8.37/.62,9.54/.36,9/.85,8.68/.17,8.29/-.67,9.21/-.88}
 \cloud[slate]{5.26/.44,4.98/-.9,6.24/1.25,5.59/1.56,6.73/.27,6.28/-.87,6.04/.93,5.81/-1.16}
 \draw[slate,dashed] (2.56,.45)--(5.77,.08)--(9.29,-.08);
 \draw[rust,thick] (0,0)--(2.56,.45);
 \node[selected,label=below:$C_1$] at (0,0) {};
 \node[selected,label=below right:$C_2$] at (2.56,.45) {};
 \node[optcenter,fill=ink,label=below:blue] at (5.77,.08) {};
 \node[selected,label=below left:$C_3$] at (9.29,-.08) {};
 \node[above] at (1.47,2.31) {A red component of two active cells};
 \node[above] at (9.25,2.31) {An isolated red cell};
 \node[below,sea] at (1.3,-1.96) {Choose centers jointly on $Y_{C_1}\cup Y_{C_2}$.};
 \node[below,rust] at (9.15,-1.96) {Use a stored choice on $Y_{C_3}$.};
\end{tikzpicture}
\caption{The squares are representatives of retained cells. A blue neighbor separates two red components. The circles indicate the radius-$3L$ tests defining $Y_C$. Overlap within a component is allowed. Between components the point sets are disjoint, so we can add their attainable counts.}\label{fig:components}
\end{figure}

\paragraph{Processing a red component.}
For a red component $H$ let $Y_H=\bigcup_{C\in H}Y_C$. Ignore components with more than $k$ cells. For $0\le j\le k$ and $0\le b\le\lceil 2P/\Delta\rceil$, compute an attainable number $F_H(j,b)$ of points in $Y_H$ that can be assigned to at most $j$ centers for estimated cost at most $b\Delta$. Start all entries at zero and maximize over the following choices.
\begin{enumerate}
\item For a singleton $H=\{C\}$ and $j\ge1$, allow the stored choice attaining $Q_C(b)$. This option is always available, even if the construction of $R_C$ stopped early.
\item We may choose centers jointly from $V_H=\bigcup_{C\in H}V_C$. Skip this option if any $V_C$ is unavailable or if
\[
 \sum_{C\in H}\big(|R_C|+f(A_C,R_C)/\Delta\big)>k+65(D+1)(k+P/\Delta) .
\]
Compute the individual terms once during preprocessing by scanning $A_C$. Lemma~\ref{lem:localreference} ensures this test passes for every component consisting entirely of active cells. By~\eqref{eq:setsize}, whenever the test passes,
\[
 |V_H|\le (2/\delta)^{O(d)}\sum_{C\in H}\left(|R_C|+\frac{f(A_C,R_C)}{\Delta}\right)\le k(2/\delta)^{O(d)} .
\]
Enumerate the subsets of $V_H$ of size at most $k$. For each subset and each cost bound, take the cheapest points of $Y_H$ according to their minimum estimated cost at the chosen centers. Use the resulting count for every $j$ at least the size of the subset.
\end{enumerate}
The second option uses the same interval calculation as Section~\ref{sec:hist}. Refine the cost intervals of the at most $k$ centers by their endpoints and those of $Y_H$. Within each resulting interval all points have the same minimum estimated cost. Sort the intervals by this cost and use their multiplicities. This costs at most $M$ per subset. Some reference centers in $V_H$ may lie outside the cells of $H$. We use them only to serve points of $Y_H$, and repeated openings across components can be merged without capacities.

\paragraph{Combining components.}
Maintain the largest attainable count $F(j,b)$ over components processed so far, with at most $j$ centers and cost at most $b\Delta$. Initialize $F(j,b)=0$. On processing $H$, update
\[
 F_{\rm new}(j,b)=\max_{\substack{0\le i\le j\\0\le a\le b}}
 \{F(j-i,b-a)+F_H(i,a)\}.
\]
The sets $Y_H$ are disjoint, so this recurrence counts distinct points. Return the assignment with the smallest $b$ for which $F(k,b)\ge m$, dropping any surplus. Store the choices and interval counts so only the final answer needs to be expanded to individual points.

\begin{proof}[Proof of Theorem~\ref{thm:geo} without capacities]
Consider the coloring above. For each singleton introduced by Lemma~\ref{lem:ranking} use the first option, keeping just the required count. For the original retained clusters use~\eqref{eq:wholemove} in the second option. Taking the union of the corresponding centers within each component uses at most the number of original clusters there. By disjointness of the $Y_H$, the combined true cost $C$ satisfies
\begin{align*}
 C &\le \sum_i\big((1+650\delta)f(G_i,c_i)+2\Delta\big)\\
 &\le (1+650\delta)\opt+2k\Delta
 \le \opt+652\delta P\le2P .
\end{align*}
We have $C\le2P$, so we can apply~\eqref{eq:singleestimate} once to the entire assignment. This incurs the additive error $\Delta$ just once, including for the replacement clusters. Round its estimated cost up separately in each of at most $k$ nonempty components. The sum of the rounded costs is at most
\begin{align*}
 \bar C+k\Delta
 &\le(1+\delta)(\opt+652\delta P)+\Delta+k\Delta\\
 &\le\opt+656\delta P\le(1+\eps)\opt\le2P .
\end{align*}
For a singleton the stored maximum at its rounded cost is at least the required count, since the original stored assignment with surplus removed is feasible at this cost. Thus the rounded choices occur in the tables. The dynamic program serves at least $m$ points at the stated cost.

For $s=|V_H|$, the number of subsets in the second option is bounded by
\[
 \sum_{j=0}^k\binom{s}{j}\le \binom{s+k}{k}
 \le \left(\frac{e(s+k)}{k}\right)^k\le (2/\delta)^{O(dk)} .
\]
The first inequality follows by extending each subset to size $k$ with a prefix of $k$ new elements. Only the polynomially many retained cells enter the coloring and the tables. Including all guesses for $P,L$, preprocessing and subsequent work take at most
$MN+(2/\delta)^{O(dk)}M$, where $M=k^{O(1)}(2/\delta)^{O(d)}\log^{O(1)}(2N)$. To see why the second term remains singly exponential, first absorb the polynomial in $k$ into $2^{O(k)}$. The exponent of the logarithm is absolute, so
\begin{align*}
 (2/\delta)^{O(dk)}M
 &\le(2/\delta)^{O(dk)}\log^{O(1)}(2N)\\
 &\le(2/\delta)^{O(dk)}\sqrt N\\
 &\le(2/\delta)^{O(dk)}+N ,
\end{align*}
where the last step uses $2ab\le a^2+b^2$. For $MN$, if $k\le\log(2N)$ we get $(2/\delta)^{O(d)}N\log^{O(1)}(2N)$. Otherwise $N<e^k$ and $MN$ fits in $(2/\delta)^{O(dk)}$.

 The Euclidean discretization in Section~\ref{sec:continuous} uses just one common set of grid locations without capacities. The extra factor $1+8\delta$ in cost gives at most $(1+8\delta)(1+1312\delta)\le1+\eps$, and the enlarged input size fits the same running time. This proves the claimed bound.
\end{proof}

\bibliographystyle{alpha}
\bibliography{main}
\appendix
\section{Finitely Many Tests for Assignment Prices}\label{app:tests}

\begin{proof}[Proof of Lemma~\ref{lem:tests}]
Fix the index $i$. Write $\alpha_j=\lambda_j-\lambda_i$ for $j=0,\ldots,t$, so $\alpha_i=0$. On a coordinate $(x,r)\in\Omega_i$ the indicator in both tests is
\[
 \one\{r+\lambda_i<\beta_x\}=\prod_{j=0}^t\one\{r<B_{xj}+\alpha_j\}.
\]
For $j\ne i$ its $j$-th factor is nondecreasing in $\alpha_j$. In the second test the other factor involving $\alpha_j$ is $1-p_j(x,r-\alpha_j)$. In the first test use $1-y_j(x,r-\alpha_j)$ instead. Extend a present row by zero at negative arguments and by one at and above $B_{xj}$. The latter convention has no effect on the tests, since the indicator is then zero. Keep an absent row identically zero. Both complementary factors are now nondecreasing in $\alpha_j$. The dummy contributes only an indicator.

For each $j\ne i$, consider the vector of its one or two factors over all coordinates in $\Omega_i$. As the integer $\alpha_j$ increases, this vector changes only at a finite list of breakpoints. For the indicator the breakpoint at $(x,r)$ is $r-B_{xj}+1$. For a row in $U_j$ the other factor can change only at $\alpha_j=r-b+1$ for some $b\in\{0,\ldots,B_{xj}\}$, where $r-\alpha_j$ drops from $b$ to $b-1$. Enumerate these integers for each coordinate, sort the breakpoints and include a value below the first one. This takes polynomial time in $M,N,k$ since a present row has at most $M$ entries. Empty coordinate sets require a single empty test.

Retain the first vector. Scanning in order, retain a new vector whenever its $\ell_1$ distance from the last retained one exceeds $\gamma M/(2k)$. By coordinatewise monotonicity this distance is the increase in the sum of the entries. The sum is always in $[0,2M]$, so at most $1+4k/\gamma$ vectors are retained. Every vector is approximated within $\gamma M/(2k)$ by one retained vector.

Take all combinations of the retained choices over the at most $k$ varying differences, keeping $\alpha_i=0$. Evaluate~\eqref{eq:tan} or~\eqref{eq:replace} at each combination. We check how the errors in the factors combine. For two lists of factors $a_j,b_j\in[0,1]$, replacing them in order gives
\begin{align*}
 \left|\prod_j a_j-\prod_j b_j\right|
 &=\left|\sum_j(a_j-b_j)\prod_{l<j}b_l\prod_{l>j}a_l\right|\\
 &\le\sum_j|a_j-b_j|.
\end{align*}
This covers the indicator and the whole test~\eqref{eq:replace}. For~\eqref{eq:tan} the additional factor is the $(k-1)$-st power of the mean of $k$ complements. Applying the same inequality to $k-1$ copies of this mean bounds its change by $(k-1)/k$ times the sum of the changes in the complements. For $k=1$ the power is constant. Thus in each case summing first over coordinates, then over the varying differences, bounds the total error by $\sum_{j\ne i}\gamma M/(2k)\le\gamma M$. This proves the claimed size and accuracy.
\end{proof}

\paragraph{Bit complexity.}
For rational input distances, radii in the geometric grids used for the general-metric algorithms can be compared by their $\ell$-th powers. The upper bound $b_{xi}$ is a maximum of actual costs. The rounded integer costs in Lemma~\ref{lem:freeze} require only ordinary rational arithmetic. A very large frozen cost affects the bit length of a breakpoint but never the number of breakpoints. For the estimates in Section~\ref{sec:updates}, maintain a common denominator. Each product or integer power in a test multiplies the bit length of this denominator by at most $O(k+1)$ and adds $O(k\log(2k))$ bits. Each update adds the length of the step size, and clipping and sorting preserve the denominator. The depth is polynomial in $h,k,1/\delta$, so the bit complexity remains within the FPT bound, times a polynomial in the input bit length.

\section{Euclidean Space of Arbitrary Dimension}\label{app:metrics}
In this appendix we prove Theorem~\ref{thm:scheme}. The input contains a finite set of candidate centers in $\R^d$. Theorem~\ref{thm:transfer} reduces the problem to grouping these candidates so that we can exchange centers within each group at small total cost on the shared points.

A ball in high dimension may contain arbitrarily many candidates at pairwise distance comparable to its radius. For example, consider an orthonormal basis in the unit ball. If the points to be served are the basis vectors themselves, then replacing one candidate by another changes the distances of only two points. This suggests comparing candidates by their average effect on the points, even when the candidates are far apart.

\subsection{Comparing Candidates in a Ball}\label{sec:pack}
\begin{lemma}\label{lem:spaces}
Let $A$ be a set of points and $V$ a set of candidates in a common Euclidean ball of radius $R>0$. For any $0<\lambda\le1$, a deterministic algorithm using only distances partitions $V$ into at most $2^{O(\lambda^{-4}\log(2/\lambda))}$ classes such that for all $v,w$ in the same class,
\begin{equation}\label{eq:pack}
 \sum_{x\in A}|d(x,v)-d(x,w)|\le\lambda R|A| .
\end{equation}
\end{lemma}
\begin{proof}
If $A$ is empty, one class suffices. Otherwise, scan $V$ and keep a candidate whenever its average absolute difference in~\eqref{eq:pack} from every candidate already kept exceeds $\lambda R/2$. Assign each candidate to the first one kept within this threshold. The triangle inequality proves~\eqref{eq:pack}. It remains to bound the number kept.

Translate the center of the ball to the origin and rescale to $R=1$. We will partition $V$ so that two candidates in the same part have average absolute difference at most $\lambda/2$. Each part then contains at most one of the candidates kept by the algorithm. We need the partition only for the analysis.

Set $\zeta=\lambda^2/32$. Consider the matrix $M=|A|^{-1}\sum_{x\in A}xx^\top$. Since $\mathrm{tr}(M)\le1$, at most $\zeta^{-2}$ eigenvalues are at least $\zeta^2$. Let $L$ be the span of the corresponding eigenvectors. Group candidates by intervals of length $\zeta$ for their squared norms, and by the nearest point in a $\zeta$-net of the unit ball in $L$ for their projections. Taking a maximal separated net, the balls of radius $\zeta/2$ around its members have disjoint interiors and lie in a ball of radius $1+\zeta/2$. The number of groups is thus at most
\[
 (1+\lceil 1/\zeta\rceil)(1+2/\zeta)^{1/\zeta^2}
 =2^{O(\lambda^{-4}\log(2/\lambda))}.
\]
For $v,w$ in the same group, the projection of $v-w$ onto $L$ has norm at most $2\zeta$ and the orthogonal component has norm at most two. Consequently,
\begin{align}
 \frac1{|A|}\sum_{x\in A}\langle x,v-w\rangle^2
 &=(v-w)^\top M(v-w)\notag\\
 &\le (2\zeta)^2\mathrm{tr}(M)+2^2\zeta^2\le8\zeta^2 .\label{eq:projection}
\end{align}
Expanding the squared distances and applying Cauchy--Schwarz gives
\begin{align}
 \frac1{|A|}\sum_{x\in A}\big|\|x-v\|^2-\|x-w\|^2\big|
 &\le\big|\|v\|^2-\|w\|^2\big|+\frac2{|A|}\sum_{x\in A}|\langle x,v-w\rangle|\notag\\
 &\le \zeta+2\sqrt{8\zeta^2}\le 8\zeta .\label{eq:squarepack}
\end{align}
For nonnegative $u,t$ we have $(u-t)^2\le |u^2-t^2|$. Applying this inequality to each pair of distances yields
\begin{align*}
 \left(\frac1{|A|}\sum_{x\in A}\big|d(x,v)-d(x,w)\big|\right)^2
 &\le\frac1{|A|}\sum_{x\in A}\big(d(x,v)-d(x,w)\big)^2\\
 &\le 8\zeta=\lambda^2/4.
\end{align*}
This proves the desired bound. In particular the algorithm need not compute the eigenspaces or construct a net.
\end{proof}

\subsection{From One Ball to All Shared Points}\label{sec:profiles}

Let $R$ be the reference centers of Lemma~\ref{lem:ref}, and assign each $x\in U$ to a nearest $a(x)\in R$. Write $t_x=d(x,a(x))$ and $C=110h$, so $\sum_x t_x^\ell\le CP$. Consider one reference center $a$ and a candidate $v$ at distance about $r$ from $a$. For $t_x$ much smaller than $r$, the distance to $a$ almost determines the cost at $x$. For $t_x$ much larger than $r$, any movement of order $r$ has little effect. Only intermediate distances require~\eqref{eq:pack}.

The following proof uses only the average-distance guarantee~\eqref{eq:pack}. The classes can therefore be intersected over the reference centers without having to guess the points that each candidate will serve.

\begin{lemma}\label{lem:classes}
One can partition $\F$ into at most $2^{\mathrm{poly}(k,1/\eps)}(\log(2N))^{O(h)}$ classes with the following property. For any disjoint $A_i\subseteq U$ assigned to at most $k$ candidates $c_i$ with total cost $C_U\le 2P$, replacing each $c_i$ by any $c_i'$ in its class gives
\[
 \sum_i f(A_i,c_i')\le C_U+40\delta P .
\]
\end{lemma}
\begin{proof}
For empty $U$ take one class. Otherwise let $L=P^{1/\ell}$. For each $a\in R$, group candidates according to $d(a,v)$. Use an initial interval below $\delta L/(2n)$ and geometric intervals $[r,(1+\delta)r)$ up to the first endpoint above $8(C+2)nL$. Group the rest together. A pair $(x,c_i)$ used in the comparison with $a(x)=a$ avoids this last interval since $d(a,c_i)\le (C^{1/\ell}+1)(2P)^{1/\ell}\le 8(C+2)nL$.

In each geometric interval apply~\eqref{eq:pack} to its candidates and the points
\[
 A(a,r)=\{x:a(x)=a,\ \delta r\le t_x\le r/\delta\},
 \qquad R_{\rm ball}=r/\delta,\qquad
 \lambda=\delta^{2\ell+1}/(8kC).
\]
Both populations lie in this ball about $a$. Intersect the partitions for all $a\in R$. Each partition has $O(\delta^{-1}\log(2Cn/\delta))$ intervals, each split into at most $2^{\mathrm{poly}(1/\lambda)}$ classes. This gives the claimed size since $|R|\le3h$ and $h$ is polynomial in $k/\eps$.

For the cost bound, charge $x\in A_i$ according to the interval of $c_i$ at its own $a(x)$. In the initial interval the distance increases by at most $\delta L/n$. Let $C_0$ be the original cost of just these points. By Minkowski's inequality the increase on them is bounded by
\begin{align*}
 (C_0^{1/\ell}+n^{1/\ell}\delta L/n)^\ell-C_0
 &\le (C_0^{1/\ell}+\delta L)^\ell-C_0\\
 &\le ((1+\delta)^\ell-1)2P\le6\delta P .
\end{align*}
The difference is nondecreasing in $C_0$, so the second line uses $C_0\le2P$ and $L=P^{1/\ell}$.

In a geometric interval write $d_x=d(x,c_i)$. If $t_x<\delta r$, then $d(x,c_i')\le(1+2\delta)r$ and $d_x\ge(1-\delta)r$. If $t_x>r/\delta$, then $d(x,c_i')\le d_x+2(1+\delta)r$ and $d_x\ge r/\delta-(1+\delta)r$. Thus
\[
 \frac{d(x,c_i')}{d_x}\le
 \begin{cases}
 (1+2\delta)/(1-\delta),&t_x<\delta r,\\
 1+2\delta(1+\delta)/(1-\delta(1+\delta)),&t_x>r/\delta .
 \end{cases}
\]
Both bounds are at most $1+4\delta$. The extra cost on these points is at most $((1+4\delta)^\ell-1)C_U\le9\delta\cdot2P$.

Finally, both distances on $A(a,r)$ are at most $2R_{\rm ball}$. The function $t\mapsto t^\ell$ has derivative at most $4R_{\rm ball}^{\ell-1}$ on this interval. Apply~\eqref{eq:pack} and then use $t_x\ge\delta r=\delta^2R_{\rm ball}$ on this annulus. For one $i,a$ this gives
\begin{align*}
 &\sum_{x\in A(a,r)}|d(x,c_i')^\ell-d(x,c_i)^\ell|\\
 &\qquad\le 4R_{\rm ball}^{\ell-1}\sum_{x\in A(a,r)}|d(x,c_i')-d(x,c_i)|\\
 &\qquad\le 4\lambda R_{\rm ball}^{\ell}|A(a,r)|
 \le\frac{4\lambda}{\delta^{2\ell}}\sum_{x\in A(a,r)} t_x^\ell
 \le\frac{\delta}{kC}\sum_{x\in A(a,r)} t_x^\ell .
\end{align*}
For fixed $i$, each $a$ contributes just one interval and the annuli for different $a$ are disjoint by the choice of $a(x)$. Summing first over $a$ and then over at most $k$ indices therefore costs at most $k\cdot\delta/(kC)\cdot CP=\delta P$. Adding the three bounds proves the lemma.
\end{proof}

In particular, the time to construct the classes is polynomial per class up to parameter factors, since each local packing is found by a greedy scan and intersections can be formed by sorting the class identifiers. With $h=O(k^2/\delta)$ and $D=O(k/\delta)$, the powers of $\log(2N)$ in the entire enumeration have degree polynomial in $k,1/\delta$. Theorem~\ref{thm:transfer} therefore gives $2^{\poly(k,1/\eps)}N^{O(1)}$ time.

\clearpage
\subsection{A Lower Bound on the Number of Distance Queries}\label{sec:queries}

Suppose a distance oracle gives access to the Euclidean input. Even for $k=2$, a single exceptional entry can determine the optimal centers. When $z$ is a constant fraction of the input, finding this entry can require a quadratic number of queries.

\begin{proposition}
For $k=2$, $n-z\ge3$ and any factor strictly smaller than $2^\ell$, an algorithm with success probability at least $2/3$ requires $\Omega(z^2)$ distance queries in the worst case when $\F=X$, and $\Omega(z|\F|)$ for separate candidate centers as $z,|\F|$ grow. The examples are Euclidean and have no binding capacities.
\end{proposition}
\begin{proof}
First let $\F=X$. Place $n-z-2$ points at a common location and $z+2$ points at distinct locations at distance ten from it. The latter locations have pairwise distance two except for a uniformly random pair at distance one. The optimum is one by opening the first location and an endpoint of the pair. Indeed at least three locations must be served, and to pay less than $2^\ell$ some point must traverse the exceptional pair.

Fix the random bits of the algorithm and follow its queries with all distances in the second group equal to two between distinct locations. Until the algorithm queries the exceptional pair its transcript agrees with this one. There are $\binom{z+2}{2}$ possible exceptional pairs. At most $Q$ occur among the queries on the fixed transcript, and at most $2(z+1)$ are incident to one of its output centers. For every other pair the algorithm fails. Thus the probability of success is at most
\[
 \frac{Q+2(z+1)}{\binom{z+2}{2}}
 =\frac{Q}{\binom{z+2}{2}}+\frac{4}{z+2} .
\]
Averaging over the random bits gives the same bound for a randomized algorithm. For success probability at least $2/3$ this requires $Q=\Omega(z^2)$.

For separate candidate centers use one candidate center and $n-z-1$ points at the first location. In the second group take $z+1$ points and $|\F|-1$ candidate centers, and choose the exceptional pair uniformly among pairs consisting of a point and a candidate center. Its center must be opened. The probability is at most $Q/((z+1)(|\F|-1))+2/(|\F|-1)$.

To realize either instance in Euclidean space, take unit vectors $e_1,\ldots,e_s$ with all pairs orthogonal except the exceptional pair, whose inner product is $3/4$. Such a pair can be placed in its own two-dimensional subspace. Place the second group at $\sqrt{2}e_i$ and the first location at $\sqrt{98}e_0$ on an orthogonal axis. Then
\[
 \|\sqrt{2}e_i-\sqrt{2}e_j\|^2=4-4\langle e_i,e_j\rangle
 \qquad\text{and}\qquad
 \|\sqrt{98}e_0-\sqrt{2}e_i\|^2=100,
\]
as required.
\end{proof}

\end{document}